\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,microtype,xcolor,fancyhdr}
\usepackage[textwidth=5.78in,textheight=8.38in,centering,headheight=16pt,headsep=18pt,footskip=27pt]{geometry}
\definecolor{ink}{HTML}{162E46}
\definecolor{sea}{HTML}{00665F}
\definecolor{stone}{HTML}{466172}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Universal inequalities for zero-error codes, Shannon capacity and field bounds},pdfauthor={},pdfsubject={Strong products of graphs},pdfkeywords={Shannon capacity, independence number, Lovasz theta, fractional Haemers bound}}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.3ex \@plus -1ex \@minus -.2ex}{2.1ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.1ex\@plus -1ex \@minus -.2ex}{1.35ex \@plus .2ex}{\normalfont\large\bfseries\color{sea}\raggedright}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}

\newcommand{\Th}{\Theta}
\newcommand{\tv}{\vartheta}
\newcommand{\Hf}{\mathcal H_f}
\newcommand{\Hi}{\mathcal H_{\inf}}
\newcommand{\HH}{\mathcal H}
\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathbb N_0}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}
\newcommand{\cL}{\mathcal L}

\newcommand{\cP}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ch}{\operatorname{char}}
\newcommand{\one}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\thispagestyle{empty}
\begingroup
\setlength{\parindent}{0pt}
{\color{sea}\sffamily\bfseries\small ZERO-ERROR INFORMATION THEORY}
\hfill{\small 16 December 2026}\par
\vspace{13pt}{\color{sea}\hrule height 1pt}\vspace{23pt}
{\color{ink}\raggedright\fontsize{24}{29}\selectfont\bfseries
Universal inequalities for\\
zero-error codes, Shannon\\
capacity and field bounds\par}
\vspace{22pt}
{\color{sea}\sffamily\bfseries Abstract}\par\medskip
For strong products of finitely many graphs we characterize the
universal affine inequalities among the logarithms of independence
numbers, Shannon capacities and fractional Haemers bounds. We allow prescribed fields of distinct
characteristics and optimization over all fields for each product.
If the optimized bound is omitted, the Lov\'asz number may replace
the characteristic-zero row. The test is a finite linear program.
Concatenation and fractional packing give the necessary constraints
on the tables. We construct graphs realizing every feasible table
to arbitrarily small error after a common scaling. We also treat
overlapping sets of allowed characteristics.\par\medskip
The construction assigns a separate rank bound to each pattern of
parts used by a code. On a connected graph of every sufficiently
large order $N$, the capacity can equal the independence number and
be $N^{o(1)}$, while the Lov\'asz number and the fractional Haemers
bounds over all fields are simultaneously $N^{1-o(1)}$.
We
give quantitative estimates and realize arbitrary finite intersection
patterns in the asymptotic spectrum away from these bounds.\par\medskip
For independence numbers and capacities alone we give a second
construction. On a finite set of schedules closed under taking
subproducts it realizes feasible integral one-use and rational
asymptotic logarithms exactly up to a common factor per use.
A common block length attains capacity for all these products.
Every rational polytope also occurs as a translated logarithmic
image of the spectral points minimizing one graph product.\par\medskip
{\small\color{stone}MSC 2020\quad 05C69, 05C76, 94A15, 05C50.}
\endgroup

\clearpage
\tableofcontents

\section{Introduction}
A transmitter uses channel $A$ once on Monday and channel $B$ twice
on Tuesday. The best
zero-error code for these three uses can be larger than the product
of the best codes for the two days. Even if each day is itself
repeated many times, the limiting rates need not account for the
gain from coding across days. What inequalities between the different
experiments survive every choice of channels?

We consider finite simple graphs. Two distinct letters are adjacent
when they can be confused. For graphs $X_1,\ldots,X_s$ and
$n\in\NN^s$, the schedule $n$ uses $X_i$ exactly $n_i$ times, in a
fixed order known at both ends. Denote its strong product by $X(n)$.
A code is an independent set in this product. Two different words
must have a position at which their entries are distinct and
nonadjacent. We call such a pair of entries \emph{distinguished}.
The one-use and repeated-experiment parameters are
\[
 \alpha(X(n)),\qquad
 \Th(X(n))=\lim_{r\to\infty}\alpha(X(rn))^{1/r}.
\]
We take logarithms to base two unless explicitly indicated otherwise. The zero vector represents a
one-vertex graph. All graphs are nonempty.

\subsection{One example that separates the questions}

Suppose that $s=3$. Write $A,B,C$ for the graphs. Does
\begin{equation}\label{triangle}
 \Th(ABC)^2\ \ge\ \Th(AB)\Th(AC)\Th(BC)
\end{equation}
hold, with juxtaposition denoting strong product? Yes. Concatenate
optimal long codes for the three pairs and observe that each graph
occurs twice per round. Does the same argument give
\[
 \alpha(ABC)^2\ \ge\ \alpha(AB)\alpha(AC)\alpha(BC)?
\]
It produces a code in $(ABC)^2$. There is no guarantee that this code
can be split into two independent codes in $ABC$. Our characterization
gives examples with the reverse ratio arbitrarily large.
A third question concerns a field-dependent multiplicative upper
bound. If one is free to choose a new field for each displayed graph,
which of these two behaviors occurs? It is the first. Indeed an
infimum of multiplicative parameters has a concave homogeneous
logarithm as a function of the schedule. The entire set of constraints
on this infimum, even in the presence of the other parameters, will
follow from the same reasoning and the elementary ordering of the
bounds.

To make the failure for $\alpha$ concrete, take the eight zero-one
schedules and the following prospective logarithms, in units of a
large common scale.
\[
\begin{array}{lccc}
\toprule
 \text{support size}&\log\alpha&\log\Th&
        \log\text{(best fractional field bound)}\\
\midrule
 1&0&0&1\\
 2&1&1&2\\
 3&1&3/2&3\\
\bottomrule
\end{array}
\]
The empty schedule gives zeros. The first column permits one
disjoint pair inside a triple. The second permits half a copy of
each pair. The last is linear. We shall obtain one sequence of graph
triples converging to this table after normalization. Thus the right
side of the proposed independence inequality has three units of
exponent and the left has two.

\subsection{Results and scope}

Theorem~\ref{main} gives the general test. At the one-use level
one may add values on schedules that fit integrally. At the capacity
level and for the best field one may also pack schedules fractionally.
For individual fields and the Lov\'asz number the logarithms are
linear. Subject to the ordering of the applicable parameters and
nonnegativity, these rules are complete. The test includes arbitrary
coefficients on the two sides. No balance of the occurrences of each
graph is assumed.

We give two refinements. Theorem~\ref{class} allows separate
optimization over several infinite classes of primes. A specialization
constraint appears in that problem because a rational rank certificate
persists at all but finitely many primes. Theorem~\ref{joint}
addresses exact realization of the two coding columns on a finite
window. There the construction uses a family of inequalities for
weighted codes in joins of graphs. It yields exact witnesses to
failed balanced comparisons, with a common power attaining every
mixed capacity.

There are two qualifications about the main test.
First, the test concerns affine inequalities on logarithms. It gives
the closure of the tables after scaling. For example, allowing a
nonintegral independence number in the exponential of a proposed
table is harmless for this question. It would be fatal in an exact
realization problem. Section~\ref{exact} treats an exact problem
where the capacities have a prescribed lower envelope of rational
linear logarithms, up to a common linear term.

Second, one may include the Lov\'asz number together with an
arbitrary finite list of fields of distinct positive characteristics,
or one may use a characteristic-zero field in its place. We do not
characterize tables with these last two quantities specified
independently. They use the same label in the construction. The
infimum over \emph{all} fields is included in the characteristic-zero version and can
have a nonlinear logarithm even in the normalized limit.

An extremal consequence is Theorem~\ref{gap}. For all sufficiently
large orders $N$ we obtain graphs $Z$ with
\[
 \alpha(Z)=\Th(Z)=N^{o(1)},\qquad
 \min\{\tv(Z),\inf_F\Hf(Z;F)\}=N^{1-o(1)}.
\]
Here $\tv$ denotes the Lov\'asz number and $\Hf$ the fractional
Haemers bound. We give an explicit formula for the capacity. The
losses in both exponents are $O((\log\log N/\log N)^{1/4})$.
The graphs are connected and have diameter two. In particular, a
large rank over every field and at every block size can coexist with
a small capacity that is already attained by a single use.

\subsection{Related work}

Shannon introduced the zero-error problem in \cite{Shannon}.
Lov\'asz's semidefinite bound \cite{Lovasz} settles the pentagon
example and provides a multiplicative upper bound. We use the
equivalent forms discussed by Knuth \cite{Knuth}. Haemers
\cite{Haemers} used rank to give an upper bound which can be smaller
than the Lov\'asz number. The fractional version appeared in the
thesis of Blasiak \cite{Blasiak}. Bukh and Cox \cite{BC} proved its
multiplicativity and substantial separations between different
characteristics. We use their multiplicativity argument. Our uniform
lower bound has a different order of quantifiers from a separation
between characteristics. Every field must have a large bound on the
same graph, including fields chosen after the graph is known.

Alon's work on capacity of a union \cite{Alon} shows how two channels
of small individual capacity may have a large joint code. The
diagonal code in a graph and its complement is a basic instance of
the mechanism. Alon and Lubetzky \cite{ALpriv} designed modular
graphs so that specified coalitions can transmit efficiently.
Their polynomial method is particularly relevant here. The support
of a schedule will no longer suffice to describe the desired gain.
We must keep track of repeated occurrences in the same channel,
control fractional combinations of schedules and reserve specified
characteristics for independent numerical upper bounds.

Alon and Lubetzky \cite{ALpowers} also established how poorly even
a long fixed prefix of the independence numbers of powers can
predict capacity. Our one-variable tables include such discrepancies
on a logarithmic scale. We treat the whole joint table across
several channels and allow simultaneous comparisons to field bounds.
The finite test in this paper has the graphs universally quantified.
It does not evaluate the capacity of a particular input graph.

For the semidefinite estimate we adapt the Hamming distance matrix
method of Mergen \cite[Lemma~2]{Mergen}, using different weights. That work studies
the separation of the Lov\'asz number from capacity within distance
schemes. Here we need a single class in a partition of all pairs
whose theta certificate coexists with rank certificates on that
class and on every other class in prescribed characteristics.
We prove the required estimate, including its dependence on the
number of distances, directly. The final graphs combine many parts.
They need not themselves be distance graphs.

Zuiddam's duality theorem \cite{Zuiddam} expresses capacity as a
minimum over multiplicative graph parameters satisfying additional
axioms. It explains the form of the fractional constraints.
We use it only for the spectral applications and an interpretation
of the exact construction. Our direct construction gives the
fractional inequalities independently of duality and proves that
the visible constraints suffice for approximation. For the geometry
and metric properties of the space of graphs viewed through the
spectrum, see also \cite{DBBZ}.

\subsection{Outline of the proof}

Think first of an integral list of requested rewards. A list contains
several positions, each asking for one use of a particular channel.
If all positions are supplied, a code can collect the reward.
We construct the channels so that in a fixed pattern of parts no code
can collect substantially more than the total rewards of complete
lists. Partial lists with different missing positions create the main
difficulty. One fixed choice of field cannot detect all such losses.

We assign a prime to each possible selection of one scarce position
in every list. In the corresponding characteristic, the rank of an
entire list is concentrated, on the logarithmic scale, at its selected
position. After a pattern is given we can select a position with the
fewest occurrences in each list. The upper bound then counts whole
copies integrally. Using it on arbitrarily long powers gives the
fractional bound as well. Separate lists can require more uses than
any one schedule being observed. They adjust the capacity without
raising the short code sizes.

To impose the field rows we add further parts. Each added part forces
a large bound for a particular label. These parts could make the
pattern bound useless if each selection had only one prime. We
therefore give every selection many primes. At least one of them
has its own added part rarely used. This also explains how every
field can fail badly on one graph. A field chosen before the pattern
is known pays for its own part, even if other fields can handle
that part very cheaply.

\section{The finite cone}\label{cone}

\subsection{Parameters and schedules}

For a field $F$ a $d$-representation of $G$ is a matrix over $F$
with rows and columns indexed by $V(G)\times\{1,\ldots,d\}$,
partitioned into $d$-by-$d$ blocks. Require
\[
 M_{xx}=I_d,\qquad M_{xy}=0\quad\text{if $x,y$ are distinguished}.
\]
No symmetry is required. Write
\[
 \HH(G;F)=\min_{M\text{ a }1\text{-representation}}\rank M,\qquad
 \Hf(G;F)=\inf_{d,M}\frac{\rank M}{d},
\]
where the second infimum runs over all $d\ge1$ and
$d$-representations. Define
\[
 \Hi(G)=\inf_F\Hf(G;F).
\]
One can equally take the infimum over the prime fields. We give the
short specialization argument in Section~\ref{certs}. For the theorem
it is enough that the infimum is over a single family of
multiplicative bounds, and that our lower estimates hold for every
field.

Let $s\ge1$ and let $E\subseteq\NN^s$ be finite, downward closed
for coordinatewise comparison, and contain all unit vectors $e_i$.
Any finite set of schedules can be enlarged to such an $E$.
Put $E^+=E\setminus\{0\}$ and $|n|=\sum_i n_i$.
Select a finite set $P_0$ of distinct primes. At each $p\in P_0$
choose a field $F_p$ of characteristic $p$. There is also a default
parameter $B_\star$, equal either to $\tv$ or to $\Hf(-;F_0)$
for one characteristic-zero field $F_0$. Put
\[
 B_p=\Hf(-;F_p),\qquad I=P_0\cup\{\star\}.
\]
The table of a tuple of graphs $X=(X_1,\ldots,X_s)$ is
\begin{align}
 f(n)&=\log\alpha(X(n)), &g(n)&=\log\Th(X(n)),\nonumber\\
 u(n)&=\log\Hi(X(n)), & h_{ji}&=\log B_j(X_i).
 \label{table}
\end{align}
The first three functions are recorded on $E$, and $h_j$ is a row
of length $s$. In the version with $B_\star=\tv$, omit $u$. Other unwanted coordinates can be ignored by projection.

\begin{definition}\label{pack}
For $n\in E$ let
\[
 \cP(n)=\left\{\lambda\in\RR_+^{E^+}:
                   \sum_{v\in E^+}\lambda_v v\le n\right\}.
\]
Here and throughout, $\RR_+$ includes zero. A nonnegative function
$z$ on $E$, zero at zero, satisfies the fractional packing rule if
\begin{equation}\label{frac}
 z(n)\ \ge\ \sum_{v\in E^+}\lambda_v z(v)
       \qquad(n\in E,\ \lambda\in\cP(n)).
\end{equation}
The integral rule is the restriction to integer $\lambda$.
\end{definition}

Because one can use unit vectors to fill slack, equality of the
resource vectors in Definition~\ref{pack} gives the same test.
The integral rule is equivalent to the finite collection
\begin{equation}\label{int}
 f(v+w)\ge f(v)+f(w)\qquad (v,w,v+w\in E).
\end{equation}
Indeed partial sums stay in $E$ by downward closure. Adding the
missing unit vectors never reduces the total.

\begin{theorem}[Joint table]\label{main}
The closure of all tables \eqref{table} divided by a common positive
real number is the rational polyhedral cone $\mathcal C$ given by
the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f(0)=g(0)=u(0)=0$ and, for $n\in E$ and $j\in I$,
\[
 0\le f(n)\le g(n)\le u(n)\le h_j\cdot n.
\]
In the version $B_\star=\tv$, omit $u$ throughout, so the upper inequalities are $g(n)\le h_j\cdot n$ for all $j$.
\item $f$ satisfies \eqref{int}.
\item $g$ and $u$ satisfy \eqref{frac}.
\end{enumerate}
The same closure is obtained using only connected graphs of diameter
two, with the common divisor tending to infinity.
\end{theorem}

To unify the construction, set $u=g$ as a dummy target in the theta
version. This leaves the visible constraints unchanged and happens to
realize the all-field infimum at that target. This is an existence
statement about the witnesses. We impose no general comparison
between $\tv$ and $\Hi$.

\begin{corollary}[Affine test]\label{aff}
For a linear functional $L$ on visible coordinates and a real constant
$c$, the inequality $L\ge c$ on every graph table is equivalent to
$c\le0$ and $L\ge0$ on $\mathcal C$. If the latter fails, $L$ is
unbounded below even on connected graphs of diameter two.
\end{corollary}
\begin{proof}
Use one-vertex graphs for the constant. For any feasible negative
value take a sequence of approximating tables with divisors tending
to infinity. Their unscaled values tend to minus infinity. The
converse follows by inclusion.
\end{proof}

For rational inputs this is a finite test. Each $\cP(n)$ is bounded
since $\sum_v\lambda_v\le |n|$ and has finitely many rational
vertices. It suffices to use these vertices in \eqref{frac} and
test feasibility with the additional constraint $L\le-1$.
Homogeneity allows this threshold. Alternatively one can avoid
the vertex enumeration altogether.

\begin{lemma}[Supporting rows]\label{support}
For $z\ge0$ with $z(0)=0$, condition \eqref{frac} is equivalent to
the existence, for each $n\in E^+$, of a vector $a^n\in\RR_+^s$
satisfying
\begin{equation}\label{dual}
 a^n\cdot v\ge z(v)\quad(v\in E),\qquad
 a^n\cdot n=z(n).
\end{equation}
Rational $z$ admits rational choices.
\end{lemma}
\begin{proof}
Maximize the right side of \eqref{frac} over $\cP(n)$. A single
copy of $n$ is feasible, so the rule is equality of the maximum
to $z(n)$. Its linear programming dual minimizes $a\cdot n$ over
nonnegative $a$ with $a\cdot v\ge z(v)$ for all $v$. Large constant
vectors are feasible. Strong duality gives the result, including
rational attainment for rational data. Conversely apply $a^n$ to
the resource inequality of any packing.
\end{proof}

Thus one may use auxiliary variables for two families of supporting
rows, with $O(s|E|)$ variables and $O(|E|^2)$ constraints. This
size is measured in the explicitly listed downward closure. It need
not be polynomial in a sparse binary list of large exponents.

\begin{example}[Choice of field]\label{best}
Take two channels and $E=\{0,1\}^2$. Put $f=g=0$ and
\[
 u(n)=\min\{2n_1+n_2,n_1+2n_2\}.
\]
Use $(2,2)$ for each recorded field, including characteristic zero.
At each unit vector the best bound has one unit of logarithm. On
the pair it has three, whereas the capacity has zero. A single field
used on both graphs cannot achieve both one-unit upper bounds
within a normalized error less than $1/2-o(1)$, since its parameter
multiplies exactly. Each of the two displayed coefficient vectors
will receive its own prime in the construction.
\end{example}

\section{Basic inequalities and certificates}\label{certs}

\subsection{Concatenation and asymptotic growth}
Write $G^r$ for a strong power. If $a_r=\log\alpha(G^r)$, then
$a_{p+q}\ge a_p+a_q$ and $0\le a_r\le r\log|V(G)|$. For fixed $p$
and $r=hp+b$, $0\le b<p$, we have $a_r\ge h a_p$. Letting $r$
grow and then taking the supremum over $p$ gives
\[
 \log\Th(G)=\lim_{r\to\infty}\frac{a_r}{r}
           =\sup_{r\ge1}\frac{a_r}{r}.
\]
In particular $\Th(G^k)=\Th(G)^k$, and concatenating codes on powers
before taking limits gives $\Th(GH)\ge\Th(G)\Th(H)$. Inserting
a fixed word shows monotonicity under addition of positions. Hence
$g$ satisfies \eqref{frac}. For rational weights clear denominators,
use supermultiplicativity on the integer packing and apply the
power identity on the left. Rational points are dense in $\cP(n)$.
The corresponding one-use argument gives \eqref{int}.

\subsection{Field certificates}
A restriction of a $d$-representation to an independent set of size
$m$ gives $I_{dm}$. Thus $\alpha(G)\le\Hf(G;F)$. We include
the proof of multiplicativity from \cite{BC}, since the normalization
by block size is important here.

\begin{lemma}\label{mult}
For each field $F$ and all graphs $G,H$,
\[
 \Hf(GH;F)=\Hf(G;F)\Hf(H;F).
\]
\end{lemma}
\begin{proof}
Tensor representations, ordering indices by vertex pairs first.
The diagonal blocks are identities and a distinguished pair has
a zero block in at least one factor. Rank multiplies, so taking
independent infima gives the upper bound.

Conversely take a $d$-representation $M$ of $GH$. The principal
group of blocks belonging to a fixed $x\in V(G)$ is a
$d$-representation of $H$, hence has rank at least
$k=\lceil d\Hf(H;F)\rceil$. Select the rows and columns of an
invertible $k$-minor in each such group. The row and column choices
may differ. For distinguished $x,x'$ the entire rectangular group
between them is zero since no second coordinate can undo the
distinction. Normalize the diagonal groups of the selected matrix
to identities by left multiplication by a block diagonal inverse.
This gives a $k$-representation of $G$ of rank at most $\rank M$.
Consequently
\[
 \rank M\ge k\Hf(G;F)\ge d\Hf(H;F)\Hf(G;F).
\]
Take the infimum.
\end{proof}

In particular $\Th(G)\le\Hf(G;F)$. On disjoint unions one can take
a block diagonal of representations after repeating each to a common
block size. The reverse bound follows from the forced zeros between
components. Restricting to an induced subgraph or adding edges can
only decrease the bound.

\begin{lemma}\label{primefield}
For the prime subfield $K$ of $F$, $\Hf(G;K)=\Hf(G;F)$.
\end{lemma}
\begin{proof}
The extension direction is immediate. Given a $d$-representation
over $F$ of rank $r$, a factorization with inner dimension $r$ is
specified by polynomial equations over $K$ in the entries of two
factors. These equations prescribe identity blocks and zero blocks
on the product. Their ideal is proper by the given solution. Take a
maximal ideal containing it. The residue field $K'$ is finite over
$K$ by the weak Nullstellensatz in its residue field form
\cite[Proposition~7.9]{AM}. The factors over $K'$ thus obtained give the
same prescribed blocks.

Write $b=[K':K]$. Replace each entry in the factors by its matrix
of multiplication on $K'$ in one common basis. This preserves
addition, multiplication, zero and identity. The product now has
block size $bd$ and rank at most $br$ over $K$. The normalized
cost is at most $r/d$. Infimizing proves equality.
\end{proof}

This argument need not preserve scalar representation size. Our
lower bounds will hold in all extensions directly. For the optimized
logarithm,
\[
 u(n)=\inf_F\sum_i n_i\log\Hf(X_i;F).
\]
Each fixed sum dominates $\sum_v\lambda_v u(v)$ for all
$\lambda\in\cP(n)$ by nonnegativity. Taking the infimum proves
\eqref{frac}. The optimizing field can depend on $n$.

\subsection{Semidefinite certificates}
Write $J$ for an all-ones matrix of the appropriate order. We use
real symmetric matrices and the trace inner product. Two forms of
the Lov\'asz number \cite{Lovasz,Knuth} are
\begin{align}
 \tv(G)&=\max\{\langle J,Z\rangle: Z\succeq0,\
   \operatorname{tr}Z=1,\ Z_{xy}=0\ (xy\in E(G))\}\label{primal}\\
 &=\min\{b:\ M\succeq J/b,\ M_{xx}=1,\
 M_{xy}=0\ (x,y\text{ distinguished}),\ b>0\}.\label{theta}
\end{align}
Multiply $M$ in \eqref{theta} by $b$. The result is $bI+W$ with
$W$ supported on edges and $bI+W-J\succeq0$. This is the dual of
\eqref{primal}. Both programs are strictly feasible, by using a
normalized identity and taking $W=0$ and $b>|V(G)|$, respectively.
Equality and attainment follow by semidefinite duality \cite{VB}.

A normalized outer product of the indicator of an independent set
gives its size in \eqref{primal}. Tensor products of lower
certificates remain feasible since every edge of $GH$ has a coordinate
which is an edge. For upper certificates,
\[
 M_G\otimes M_H-\frac{J_G\otimes J_H}{b_Gb_H}
 =\left(M_G-\frac{J_G}{b_G}\right)\otimes M_H
 +\frac{J_G}{b_G}\otimes\left(M_H-\frac{J_H}{b_H}\right)\succeq0.
\]
The prescribed zeros hold as for field certificates. Thus
$\tv(GH)=\tv(G)\tv(H)$ and $\alpha(G)\le\Th(G)\le\tv(G)$.

On a disjoint union take the block diagonal of the upper certificates
$M_i$ of values $b_i$. If $s_i$ is the sum of entries of a test
vector on part $i$, the quadratic form is at least
\[
 \sum_i s_i^2/b_i\ \ge\ (\sum_i s_i)^2/\sum_i b_i.
\]
This gives the upper bound by the sum. Induced subgraphs inherit
upper certificates, and adding edges relaxes the constraints.
This proves necessity in Theorem~\ref{main}.

\begin{lemma}[Universal letters]\label{univ}
Adding a vertex adjacent to every old vertex preserves independence
numbers in products, even if applied to several factors. It also
preserves $\tv$ and each $\Hf$.
\end{lemma}
\begin{proof}
Map the new vertex to any old one. A distinguished pair cannot
contain that vertex so remains distinguished. This sends a code
injectively to a code on the old graphs. The opposite inequality
uses the induced copies. Lift an upper certificate by repeating the
chosen row and column, or block row and block column. This preserves
rank over a field and pulls back both matrices in the semidefinite
inequality in the theta case.
\end{proof}

\section{A partition of pairs}\label{partition}

Each unordered pair of different letters in a common alphabet will
have one label. A graph may omit all pairs of specified labels. The
following lemma makes those omissions inexpensive for all other
labels. We use the modular method of Alon and Lubetzky
\cite{ALpriv} and the Hamming distance matrix approach of Mergen
\cite{Mergen}. We give full proofs because the dependence on the
number of labels will matter later.

\begin{lemma}[Pair partition]\label{pairs}
Fix a finite set $P$ of positive primes and put
$\cL=P\cup\{\star\}$. For arbitrarily large $t$ there are graphs
$D_j$ on the same $t$ vertices whose edge sets partition the edges
of the complete graph. The following bounds hold for
$\eta=\eta(t)\to0$ along the construction, uniformly in the fields.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $p\in P$ and $\ch F=p$, $\HH(D_p;F)\le t^\eta$.
\item For $\ch F\notin P$, $\HH(D_\star;F)\le t^\eta$.
Also $\tv(D_\star)\le t^\eta$.
\end{enumerate}
\end{lemma}

\subsection{The alphabet and the modular matrices}
Take strings of length $k$ over $Q=k^{\lceil k^{1/3}\rceil}$ letters, $t=Q^k$. For each $p\in P$ let $q_p$ be the smallest power of $p$ at least $k^{2/3}$. Put a pair at Hamming distance $u>0$ in $D_p$ when $q_p\mid u$. This cannot happen for two primes since $q_p q_{p'}>k$ for $k>1$. Put all remaining pairs in $D_\star$.

The integer $Q$ is only an alphabet size. No field of that cardinality
is needed. The bounds on the moduli for fixed $P$ are
\[
 k^{2/3}\le q_p <p k^{2/3}\le k
\]
for large enough $k$. In particular the elementary divisibility
argument uses only that the prime powers are pairwise coprime
and pairwise products exceed $k$.

In characteristic $p$ the indicator of $q_p\mid u$ equals $\binom{u-1}{q_p-1}$ modulo $p$, including value one at zero. For $u>0$ take the coefficient of $z^{q_p-1}$ in $(1+z)^{u-1}$ using $(1+z)^{q_p}=1+z^{q_p}$. More explicitly, if $u-1=bq_p+c$ with $0\le c<q_p$, then
$(1+z)^{u-1}=(1+z^{q_p})^b(1+z)^c$. The coefficient is one
exactly when $c=q_p-1$. At $u=0$ the inverse series gives
$(-1)^{q_p-1}=1$ in the field. The use of a coefficient avoids
division by factorials that might vanish.

For each fixed row the same coefficient in
\[
(1+z)^{-1}\prod_{i=1}^k(1+z\,{\bf1}_{x_i\ne y_i})
\]
is a sum of functions depending on at most $q_p-1=o(k)$ coordinates of $y$. The dimension of this space is at most $2^k Q^{q_p-1}=t^{o(1)}$. Indeed the span of functions depending on at most $d$ coordinates has
dimension at most
\begin{equation}\label{dimension}
 \sum_{j=0}^{\min(k,d)}\binom{k}{j} Q^j\le 2^k Q^d
\end{equation}
by using the point indicators for each specified coordinate subset.
The logarithm to base $t$ of the upper bound is
$1/\log Q+d/k$. For $d=q_p-1$ both terms tend to zero.

\subsection{Characteristics missing from the list}
For the default label take the polynomial in $u$
\[
\prod_{p\in P}\ \prod_{1\le a\le k/q_p}(1-u/(a q_p)).
\]
Its degree is $O_P(k^{1/3})$. This polynomial equals one at zero and vanishes at each distance
assigned to a positive label. For fixed row it belongs to the space
in \eqref{dimension}, because $u$ is a sum of functions of single
coordinates. There are exactly
\begin{equation}\label{holes}
 b(k)=\sum_{p\in P}\lfloor k/q_p\rfloor\le |P| k^{1/3}
\end{equation}
omitted positive distances, accounting for the degree.

A denominator can still vanish in a field of positive characteristic
outside $P$ if the characteristic divides $a$.
The only outstanding characteristics outside $P$ are primes $\ell\le k^{1/3}$. For each such $\ell$ use the divisibility indicator for the least
power $q$ of $\ell$ strictly larger than $k^{1/3}$. We have
\[
 k^{1/3}<q\le k^{1/3}\ell\le k^{2/3},
 \qquad q q_p>k\quad(p\in P).
\]
By coprimality none of its positive multiples through $k$ can
be a multiple of any $q_p$. Thus the indicator fits $D_\star$
in characteristic $\ell$. The same coefficient proof bounds
its rank by $2^kQ^{q-1}$. This proves the required uniformity
without excluding a set of small characteristics.

\subsection{The theta estimate}

We prove the semidefinite estimate with explicit dependence on the
number of holes. For $D\subseteq\{0,\ldots,k\}$ containing zero,
let $G_D$ connect pairs of different words whose distance belongs
to $D$.

\begin{lemma}\label{distance}
For the alphabet above, uniformly in $D$ for all large $k$,
\[
 \tv(G_D)\le 2 k^{3k}Q^{k+1-|D|}.
\]
\end{lemma}
\begin{proof}
Let $A_j$ be the distance-$j$ matrix. Write $b(j)$ for the number of omitted distances from 1 through $j$, so $b(k)=k+1-|D|$. With $\delta=k^{-3}$ take
\[
M=\sum_{j\in D}\delta^j Q^{-b(j)} A_j .
\]
On the tensor subspace with $r$ constant factors and $k-r$ factors perpendicular to constants, $A_j$ has eigenvalue
\[
[z^j] (1+(Q-1)z)^r(1-z)^{k-r}
\]
by the generating matrix identity
\[
 \sum_{j=0}^k z^j A_j=\bigotimes_{\ell=1}^k(I_Q+z(J_Q-I_Q)).
\]
Indeed the constant line has eigenvalue $Q-1$ for $J_Q-I_Q$
and the orthogonal complement has eigenvalue $-1$.

For $j\le r$ the leading term is $\binom rj(Q-1)^j$.
Relative to it the term taking $a$ powers from the second polynomial
has magnitude
\[
 \frac{\binom r{j-a}}{\binom rj}\binom{k-r}{a}(Q-1)^{-a}
 \le\left(\frac{k^2}{Q-1}\right)^a,
\]
by comparing consecutive binomial coefficients. The relative
sum for $a\ge1$ is $o(1)$ uniformly in $j,r$. Since
$(1-1/Q)^k\to1$, the eigenvalue is at least $Q^j/2$ for large $k$.

For $j>r$ the term taking $r-a$ powers from the first polynomial
is bounded in absolute value by $k^a k^{j-r+a}Q^{r-a}$.
Summing the geometric majorant gives
\[
 k^{j-r}Q^r \sum_{a\ge0}(k^2/Q)^a\le 2k^{j-r}Q^r.
\]

Take the largest $j_0\in D$ at most $r$. Its positive contribution is at least $\delta^{j_0}Q^{j_0-b(j_0)}/2$. The terms with $j>r$ together have magnitude at most
\[
2\delta^{j_0} Q^{j_0-b(j_0)}\sum_{l\ge1}(k\delta)^l
\]
because $b(j)\ge b(j_0)+r-j_0$ and $k^{j-r}\le k^{j-j_0}$. The first of these inequalities holds because all distances
strictly above $j_0$ and at most $r$ are missing. As
$2\sum_{l\ge1}(k\delta)^l<1/2$ for large $k$, this tail is
smaller than the contribution at $j_0$. Every other term through
$r$ is nonnegative. Hence $M$ is positive semidefinite. At $r=k$ its row sum is at least $\delta^k Q^{k-b(k)}/2$. Here at $r=k$ we used $k-j_0=b(k)-b(j_0)$.
If $\rho$ denotes this row sum, the projector on constants is $J/t$.
Thus $M\succeq\rho J/t$ by the orthogonal decomposition above.
The diagonal is one and the prescribed zeros hold, so
\eqref{theta} gives the claimed bound $t/\rho$.
\end{proof}

Use $D$ consisting of zero and the distances of $D_\star$.
The exponent of the theta bound is at most
\[
 \frac{1+3k\log k}{k\log Q}+\frac{b(k)}k=o(1)
\]
by \eqref{holes}. Together with \eqref{dimension} and the
characteristic estimates this completes Lemma~\ref{pairs}.

\subsection{How to use the partition}

For a set $C$ of labels let $B(C)$ be the union on the same vertices of the $D_j$ with $j\notin C$. Call the labels of $C$ charged. A field uses its prime label if present and $\star$ otherwise. Theta uses $\star$. For an uncharged label its bound on $B(C)$ is at most $t^\eta$, with $\eta\to0$, since adding edges preserves the upper certificate. For a charged label the trivial bound is $t$.

If several sets $C$ together cover all labels, the corresponding product of $B(C)$ graphs carries the diagonal code of size $t$. Indeed each distinct pair has its unique label omitted somewhere. In particular $B(\{j\})D_j$ carries this code. Thus every parameter using label $j$ is at least $t^{1-\eta}$ on $B(\{j\})$ by multiplicativity.

For clarity write $B_j^F$ informally for any of the applicable
multiplicative parameters with label $j$. The bounds just proved
amount to
\begin{align}
 \log_t B_j^F(B(C))&\le \one_{j\in C}+\eta,\label{charge}\\
 \log_t B_j^F(B(\{j\}))&\ge 1-\eta.\label{force}
\end{align}
These inequalities have different uses. We shall add pieces using
\eqref{force} to keep an infimum over fields large. We shall use
\eqref{charge} for upper bounds in a field chosen only after the
piece in each position has been specified. In \eqref{charge} the
field estimates hold even for scalar representations. We never need
to assert multiplicativity of scalar minimum rank.

\section{Realizing the target table}\label{realization}

We now prove sufficiency in Theorem~\ref{main}. The proof is first
given for integral data. We track the error for arbitrary schedules
so that no bound on a block length enters the proof by passage to
capacity.

\subsection{Preparing the numerical data}

Take a rational feasible point $(f,g,u,h)$ of the cone, including
the dummy choice $u=g$ when appropriate. Use Lemma~\ref{support}
to add finitely many supporting vectors for $u$. Give each such
vector a distinct prime outside $P_0$ and call the set of new
primes $P_1$. Use the letter $h$ also for these additional rows.
Write
\[
 P_{\rm fix}=P_0\cup P_1,\qquad I_{\rm fix}=P_{\rm fix}\cup\{\star\}.
\]
After multiplying the whole table, including all new rows, by a
common denominator, all data are nonnegative integers and satisfy
\begin{equation}\label{minu}
 u(v)=\min_{j\in I_{\rm fix}} h_j\cdot v\quad(v\in E).
\end{equation}
Indeed every row dominates $u$ and some new row touches each
nonzero $v$. The equality at zero is automatic.

Throughout the construction $f,g,u,h$ denote these scaled targets,
not the logarithms achieved by the graphs. All achieved logarithms
will be measured to base $t$. At the end we divide these numbers
by the common denominator as well. Real feasible data follow by
rational approximation in the rational polyhedral cone. Even on a
proper face, one can take the rational solution space defined by
the active equalities and approximate there, keeping the finitely
many strict inequalities by continuity.

\subsection{Lists and positions}

Take an integer $T>\max_{v\in E}|v|$. Form two lists for each
$v\in E^+$. A list $a$ has multiplicity vector $v^a$ and reward
$w_a$ according to the following table.
\[
\begin{array}{lcc}
\toprule
 \text{list}& v^a&w_a\\
\midrule
 \text{short, based on }v&v& f(v)\\
 \text{long, based on }v&T v&Tg(v)\\
\bottomrule
\end{array}
\]
For each list choose an ordered set of $|v^a|$ positions. We call a
position in this list a \emph{role} and denote its channel by
$i(a,b)$, where $b$ indexes positions in list $a$. The channel $i$
appears $v^a_i$ times. Roles with the same channel are distinguished
by their indices, even when they ultimately carry isomorphic graphs.
A list is always nonempty, including when its reward is zero.

The desired interpretation is that one copy of every role of list
$a$ transmits $w_a$ independent letters of a $t$-letter alphabet.
An integer collection of whole lists fitting a schedule should cost
no more, on the logarithmic scale, than this total reward. For
example, if a list asks for two uses of the same channel, both roles
will be present separately in the channel. A code can choose to use
the first role repeatedly. Our upper bound has to allow this while
ensuring that repeated use of the first role alone cannot obtain the
joint reward.

For every $j\in I_{\rm fix}$ both kinds of list satisfy
\begin{equation}\label{budget}
 w_a\le h_j\cdot v^a=\sum_b h_{j,i(a,b)}.
\end{equation}
For short lists use $f(v)\le u(v)$, for long lists use
$g(v)\le u(v)$, and then apply \eqref{minu}. This simple estimate
will suffice to control all the individually prescribed row values.

\subsection{Choosing characteristics for the converse}

Let $\mathcal A$ be the set of lists and $\mathcal S$ the set
of maps $\sigma$ choosing one role $\sigma(a)$ in each list $a$.
There are $\prod_a |v^a|$ choices, a finite number independent of
the length of any code. Fix an integer $L\ge1$. For each $\sigma$
reserve $L$ distinct primes greater than $L$, disjoint from
$P_{\rm fix}$ and disjoint across different $\sigma$. Call them
auxiliary primes. Denote their union by $P_{\rm aux}$.

Apply Lemma~\ref{pairs} with
\[
 P=P_{\rm fix}\cup P_{\rm aux}.
\]
For this application $L$ is fixed. The permitted $k$ and therefore
$t$ can grow as fast as necessary. In particular one must not take
an estimate proved for fixed $P$ and apply it to an uncontrolled
sequence of largest primes. Section~\ref{extreme} treats a separate
quantitative choice in which all these sizes can be bounded together.

For every role $b$ of list $a$ create a product of $w_a$ graphs
\[
 G_{ab}=\prod_{d=1}^{w_a} B(C_{abd}).
\]
An empty product is a single letter. The index $d$ refers to a
digit of the reward, and $C_{abd}\subseteq\cL$ specifies which
labels are charged for it. Use the following rules.
\begin{enumerate}
\item For any prime reserved for $\sigma$, include that prime in
$C_{abd}$ exactly when $b=\sigma(a)$, simultaneously for all digits.
\item For each $j\in I_{\rm fix}$ choose, for each digit of list
$a$, one role to be charged $j$. At a given role $b$ allow at most
$h_{j,i(a,b)}$ such digits. This is possible by \eqref{budget},
for example by filling the roles in order with the available
digits. Choices for different labels do not interfere.
\end{enumerate}

For a fixed $a,d$ the sets $C_{abd}$ cover all labels as $b$ varies.
Hence the product over $b$ of the digit graphs has a diagonal code
of size $t$. Reorder the product over roles and digits to obtain
\begin{equation}\label{listcode}
 \alpha\left(\prod_b G_{ab}\right)\ge t^{w_a}.
\end{equation}
Explicitly the letter chosen for digit $d$ is repeated in all
roles for that digit. If two messages differ at $d$, the pair of
different letters at $d$ has some label, and at the role charged
that label the two entries are distinguished. Meanwhile each
parameter with fixed label $j$ has on $G_{ab}$ logarithm at most
$h_{j,i(a,b)}+\eta w_a$ by \eqref{charge}.

\subsection{The channels}

For each $i$, form a disjoint union containing one part $G_{ab}$ for
each role of channel $i$. Include the following additional parts.
\begin{enumerate}
\item For every $j\in I_{\rm fix}$ include $B(\{j\})^{h_{ji}}$.
\item For every $p\in P_{\rm aux}$ include
$B(\{p\})^{h_{\star i}}$.
\item Include two singleton parts.
\end{enumerate}
Finally add one universal vertex to obtain $Y_i$. The two
singletons have distance two and all other pairs have distance at
most two. By Lemma~\ref{univ} the last vertex can be ignored in
all the estimates.

Let $J$ bound the number of parts per channel before adding this
vertex. Write
\[
 H=\max_{j\in I_{\rm fix},i}h_{ji},\quad
 W=\max_a w_a,\qquad
 \gamma=\eta(W+H)+\log_t J.
\]
The constants $H,W$ are independent of $L$. The number $J$ may
depend on $L$ but is independent of $t$ once $L$ is fixed.

\begin{lemma}[Field estimates]\label{rows}
For any parameter with label $j\in I_{\rm fix}$, its logarithm
to base $t$ on $Y_i$ is in the interval
\begin{equation}\label{rowinterval}
 [(1-\eta)h_{ji},\ h_{ji}+\gamma].
\end{equation}
For the fields of an auxiliary characteristic the lower endpoint
with $h_{\star i}$ holds. Furthermore, for $n\in E$,
\begin{equation}\label{uinterval}
 (1-\eta)u(n)\le\log_t\Hi(Y(n))\le u(n)+|n|\gamma.
\end{equation}
\end{lemma}
\begin{proof}
The part dedicated to a label forces the lower bound by
\eqref{force}, multiplicativity and induced inclusion. For the upper
bound at a fixed label, each role has already been bounded. The
part for that label costs at most $h_{ji}$ by vertex count on each
factor. Every other extra part costs at most $\eta H$ in the same
units, since none of its digits charges this label. Sum the upper
bounds before taking logarithms, losing at most $\log_t J$.

For a given field the logarithm on $Y(n)$ is a sum over the
positions. If its characteristic is in $P_{\rm aux}$, this gives
a lower bound $(1-\eta)h_\star\cdot n$. Otherwise it gives
$(1-\eta)h_j\cdot n$ for the appropriate $j\in I_{\rm fix}$.
Every one of these dominates $(1-\eta)u(n)$ when $\eta\le1$, as
we henceforth assume. The lower estimate therefore survives the
infimum. For the upper estimate use a supporting prime from $P_1$
at $n\ne0$ and apply the upper endpoint of \eqref{rowinterval}.
The zero case follows directly.
\end{proof}

In particular we have not assumed any uniform convergence of the
upper estimate for auxiliary fields. A role selected by an auxiliary
prime can cost its full reward in that characteristic even when
the corresponding default entry is zero. It is the uniform
\emph{lower} estimate and the existence of individual supporting
fields that justify the infimum.

\subsection{Bounding every pattern of parts}

For any $n\in\NN^s$ define the integer optimization problem
\begin{equation}\label{integerpack}
 I(n)=\max\left\{\sum_a z_a w_a:
           z_a\in\NN,\quad \sum_a z_a v^a\le n\right\}.
\end{equation}
Let $P(n)$ denote the relaxation to real $z_a\ge0$.
These letters for objective values will always have a schedule
argument, distinguishing them from the sets of labels. All lists
are nonempty, so both optima are finite. Put
\[
 \xi=H/L+\eta(W+H)+\log_t J.
\]

\begin{proposition}[Uniform bounds]\label{uniform}
For every $n\in\NN^s$ the constructed graphs satisfy
\begin{align}
 I(n)&\le \log_t\alpha(Y(n))\le I(n)+\xi|n|,\label{Ib}\\
 P(n)&\le \log_t\Th(Y(n))\le P(n)+\xi|n|.\label{Pb}
\end{align}
\end{proposition}
\begin{proof}
Given an integer packing, arrange its roles in the available
positions of each channel. On each complete list use \eqref{listcode}
independently. Fill unused positions with fixed letters. Every
resulting distinction remains a distinction in the entire product,
so the optimum gives the first lower bound.

For the upper bound take a code on $Y(n)$ with the universal
vertices already removed by replacement. Partition the code by
the chosen part at every position. There are at most $J^{|n|}$
patterns. In one pattern let $m_{ab}$ count uses of role $b$ of
list $a$. Put
\[
 z_a=\min_b m_{ab}.
\]
For each channel $i$, summing these minima over its roles gives
\[
 \sum_a z_a v^a_i
     \le \sum_{a,b:\,i(a,b)=i} m_{ab}
     \le n_i.
\]
Consequently these minima form an integer packing.

Take a selector $\sigma$ choosing a minimizing role in each list.
Among its $L$ primes choose $p$ for which the associated extra
parts appear at most $|n|/L$ times in total. This is possible
because each position in the pattern belongs to at most one of
those parts. Choose a field of characteristic $p$ for this entire
pattern. Its value on the product of parts bounds the number of
codewords in the pattern by Lemma~\ref{mult}.

Among roles, precisely $\sum_a z_a w_a$ digits are charged $p$.
Only extra parts dedicated to $p$ can add charged digits, and these
add at most $H|n|/L$. At most $(W+H)|n|$ digits occur overall.
Equation~\eqref{charge} gives the logarithmic upper bound
\[
 \sum_a z_a w_a + H|n|/L +\eta(W+H)|n|
\]
for the pattern. We may use a different field in another pattern
because we are summing bounds for cardinalities of disjoint classes
of messages. We make no assertion about fitting a single matrix by
mixing fields. Including the number of patterns proves \eqref{Ib}.

For every $r\ge1$, $I(rn)\le rP(n)$ by dividing the packing by $r$.
Use \eqref{Ib} at $rn$, divide by $r$ and take the limit for the
second upper bound. Conversely the relaxation at $n$ has a rational
maximizer. For an integer $r$ clearing its denominators,
$I(rn)=rP(n)$. Applying the first lower estimate at this $r$
and the supremum formula for capacity proves \eqref{Pb}.
\end{proof}

\subsection{Reading the prescribed schedules}

For $n\in E$ we claim
\begin{equation}\label{read}
 I(n)=f(n),\qquad P(n)=g(n).
\end{equation}
The zero case is immediate. For a nonzero schedule the short list
based on $n$ supplies the first lower bound. No whole long list fits
since $T>|n|$. Any packing by short lists costs at most $f(n)$ by
the integral rule. This proves the first equality.

For the relaxation use $1/T$ of the long list based on $n$ to obtain
$g(n)$. Given any fractional packing $z$, let
$\lambda_v=z_{\rm short}(v)+T z_{\rm long}(v)$, where the entries
refer to the two lists based on $v$. Then
\begin{align*}
 \sum_{v\in E^+}\lambda_v v&=\sum_a z_a v^a\le n,\\
 \sum_a z_aw_a
 &=\sum_{v\in E^+}\big(z_{\rm short}(v) f(v)
              +T z_{\rm long}(v)g(v)\big)\\
 &\le\sum_{v\in E^+}\lambda_v g(v)\le g(n).
\end{align*}
This proves the second equality. It also shows that $P$ on the
whole orthant is exactly the fractional packing extension of $g$,
since the long lists alone realize every such packing.

For fixed integral data let $L$ tend to infinity and for each $L$
choose $k\ge L$ so large that $\eta,\log_t J\le 1/L$.
Then $\xi,\gamma\to0$. Equations \eqref{rowinterval},
\eqref{uinterval}, \eqref{Ib}, \eqref{Pb} and \eqref{read}
give convergence of the entire normalized table. For rational
input with common denominator $D$ the divisor on base-two
logarithms is $D\log t$. Finally approximate a real point by a
sequence of rational points and choose one tuple for each with
normalized error below the reciprocal of the sequence index and
divisor greater than that index. This proves Theorem~\ref{main}.

\subsection{What the limits say about fields}

At every prescribed positive characteristic the upper bounds
for the individual rows even have scalar witnesses. This follows
by tensoring the scalar matrices on digits and putting the matrices
on parts into a block diagonal. The lower bound applies to the
fractional value and hence to the scalar value. On every fixed
product, tensoring the scalar witnesses and using multiplicativity
of the fractional lower estimate gives the prescribed limiting
linear row for the scalar bounds too.

In the version with no optimized parameter requested, one may
omit the supporting primes by taking only the prescribed rows
and the default. Indeed \eqref{budget} and all estimates except
\eqref{uinterval} still hold. If $P_1$ is used instead, one may
choose all of its primes larger than $L$ as well, since their
numerical targets are independent of their names. Any fixed
characteristic outside $P_0$ is then eventually assigned the
default label. Both theta and every such fixed field converge to
the default row, even if the infimum over fields converges to a
strictly smaller table. This phenomenon is possible because the
optimizing prime can vary with the graphs.

\begin{example}[Noncommuting operations]
For one graph take $E=\{0,1\}$, $f=g=u=0$ and
$h_\star=1$ at characteristic zero. Use one supporting prime
larger than $L$ at which the desired logarithm is zero. Let $Y_L$
be a witnessing graph, with scale $t_L$. Then
\[
 \inf_F \lim_{L\to\infty}\log_{t_L}\Hf(Y_L;F)=1,\qquad
 \lim_{L\to\infty}\inf_F\log_{t_L}\Hf(Y_L;F)=0.
\]
The first equality uses pointwise convergence for each fixed
characteristic, the second uses \eqref{uinterval}. In the next
construction the infimum itself stays large.
\end{example}

\section{A graph on which every field fails}\label{extreme}

We now construct a graph for every sufficiently large order. The
only parts needed are the ones forcing lower bounds. The upper
bound has to hold for arbitrary powers, while the lower bounds
must be uniform in the block size and the field.

\begin{theorem}\label{gap}
There is an absolute constant $C$ such that for every sufficiently
large $N$, writing $x=\log N$, there is a connected graph $G$ of
diameter two on $N$ vertices satisfying
\begin{align}
 \log\alpha(G)=\log\Th(G)&\le C x^{3/4}(\log x)^{1/4},\label{small}\\
 \log\min\{\tv(G),\Hi(G)\}&\ge x-Cx^{3/4}(\log x)^{1/4}.
 \label{large}
\end{align}
The construction specifies the integer $\Th(G)$ without a capacity
oracle.
\end{theorem}

In particular the logarithmic gap is $(1-o(1))\log N$, the largest
possible leading term by the trivial bound $1\le\Th\le\tv,\Hi\le N$.
The conclusion survives coding over any positive number of uses
with the same gap per use. Indeed the independence numbers are
exact powers since $\alpha(G)=\Th(G)$, and $\tv$ and $\Hi$ are
multiplicative under powers. For $\Hi$ this follows by taking an
infimum of the same powers in every field.

\subsection{Allowing a growing family of primes}

Take the same $Q,t$ as in Section~\ref{partition}, and set
\[
 L=\lfloor k^{1/3}\rfloor,\qquad J=L+1.
\]
Use $L$ distinct primes in $[k^{2/3},2k^{2/3}]$. For all large
$k$ the prime number theorem \cite{Dav} supplies enough primes,
since the count is asymptotic to $k^{2/3}/\ln(k^{2/3})$.
Set $q_p=p$. These primes themselves have the desired size.
In particular one does not have to take powers of primes from
a shorter interval.

Here are explicit checks of the parameter ranges. The products of
two moduli exceed $k$. Formula \eqref{holes} now gives
\[
 b(k)\le L k^{1/3}\le k^{2/3}.
\]
For an unlisted prime dividing one of the denominators we can
still take its least power strictly larger than $k^{1/3}$, of size
at most $k^{2/3}$. Thus all scalar matrices used for the pair
partition have rank at most $2^k Q^{2k^{2/3}}$. The theta
certificate of Lemma~\ref{distance} costs at most
$2k^{3k}Q^{k^{2/3}}$. Both are at most $t^\eta$ with
\[
 \eta=6k^{-1/3}
\]
for large $k$. For example the theta exponent is at most
$(1+3k\log k)/(k\log Q)+k^{-1/3}$, and
$\log Q\ge k^{1/3}\log k$.

This choice balances three errors. The number of forced parts
gives a term $1/L$ in the upper bound. The degree of the modular
matrices gives a term of size $k^{2/3}/k$, and the number of
omissions in the default graph gives a term at most
$Lk^{1/3}/k$. All three are of order at most $k^{-1/3}$.
The remaining loss $3\log k/\log Q$ in the semidefinite
certificate has the same size.

\subsection{The disjoint union}

Let $Y$ be the disjoint union of one copy of $B(\{j\})$ for
each of the $J$ labels. By \eqref{force} and induced inclusion,
\[
 \min\{\tv(Y),\Hi(Y)\}\ge t^{1-\eta}.
\]
For any $r\ge1$, split a code of $Y^r$ by its word of part labels.
In each of at most $J^r$ patterns some positive prime label occurs
at most $r/L$ times. Use that field. Each occurrence of its own
label costs at most $t$, while every other position costs at most
$t^\eta$. Tensor the scalar representations for this pattern. Then
\begin{equation}\label{smallY}
 \alpha(Y^r)\le J^r t^{r/L+\eta r},\qquad
 \Th(Y)\le Jt^{1/L+\eta}.
\end{equation}
All patterns receive equal upper bounds, though the matrices need
not be over the same field. In contrast, a fitting matrix for $Y$
in one field contains the full induced obstruction for that field.

We know enough about the capacity of $Y$ to force exact equality
in a larger graph. For this purpose the disjoint union would be
inappropriate, since its extra letters could be used alongside
those already present. We use the join, inserting all cross edges.

\begin{lemma}[Joining an independent alphabet]\label{joinR}
Let $Z$ be a nonempty graph and let $R$ be a positive integer with
$R\ge\Th(Z)$. Write $G$ for the join of $Z$ and an independent set
of size $R$. Then $\alpha(G)=\Th(G)=R$.
\end{lemma}
\begin{proof}
The independent side attains $R$. Fix a code in $G^n$ and divide
its words by the number $a$ of positions in $Z$. For a fixed $a$
take a word of $n$ independent uniform letters on the independent
side, and keep each codeword agreeing with these letters wherever
it uses that side. The survival probability is $R^{-(n-a)}$.

Two different survivors must now be distinguished in a position
where both use $Z$. Indeed all cross pairs are adjacent, and where
both use the other side they agree. Replace that other side by blanks.
No two surviving words become equal. Let $M$ be their number. A
surviving word has exactly $n-a$ blanks, although these can be in
different positions for different words.

Concatenate $\ell$ survivors, then fill the $(n-a)\ell$ blanks in
order using an optimal code on $Z^{(n-a)\ell}$. Different choices of
the outer words are still distinguished in some common nonblank
position. For the same outer words the blanks have a fixed pattern,
so different fillings remain distinguished. It follows that
\[
 M^\ell\alpha(Z^{(n-a)\ell})\le\alpha(Z^{n\ell}).
\]
This includes $a=n$ by the empty product convention. Taking
$\ell$th roots and limits gives $M\le\Th(Z)^a$. Thus the expected
number surviving is at most $R^a$, and the original class has at
most $R^{n-a}R^a=R^n$ members. Summing over $a$ gives
$(n+1)R^n$ as an upper bound. Taking $n$th roots and limits
finishes the proof.
\end{proof}

\subsection{Exact capacity and choice of order}

For the graph $Y$ in \eqref{smallY} take
\begin{equation}\label{explicitR}
 R=J Q^{\lceil k/L\rceil+\lceil 6 k^{2/3}\rceil}.
\end{equation}
This integer dominates the upper bound on $\Th(Y)$.
By Lemma~\ref{joinR}, joining the independent side gives exact
capacity $R$. The lower bounds on theta and all fractional field
values remain true by induced inclusion. The order is $Jt+R$.
The graph has diameter two since the two nonempty sides are joined
and the independent side contains at least two vertices.

Given a sufficiently large $N$ choose the largest integer $k\ge2$
such that
\[
 (k+1)t_k\le N,\qquad t_k=k^{k\lceil k^{1/3}\rceil}.
\]
Here $t=t_k$. We have $J=o(k)$ and
$\log_t R=O(k^{-1/3})$, so $Jt+R\le N$ for large $N$.
Pad to $N$ with universal vertices. This keeps all the claimed
estimates by Lemma~\ref{univ} and preserves a nonedge.

It remains to compare the two logarithmic scales. The ratio
\[
 \frac{\log t_{k+1}}{\log t_k}
 =\frac{k+1}{k}\,
   \frac{\lceil(k+1)^{1/3}\rceil}{\lceil k^{1/3}\rceil}\,
   \frac{\log(k+1)}{\log k}
 =1+O(k^{-1/3})
\]
allows for jumps in the ceiling. By maximality, $N<(k+2)t_{k+1}$.
Consequently
\[
 \log t\le x\le (1+O(k^{-1/3}))\log t,\qquad
 k^{-1/3}=O((\log x/x)^{1/4}),
\]
the last estimate using $x$ of order $k^{4/3}\log k$.
Use \eqref{explicitR} for the upper bound and
$(1-\eta)\log t$ for the lower bound. This proves
Theorem~\ref{gap}.

\section{Consequences for the asymptotic spectrum}\label{spectrum}

\subsection{Intersections of sublevel sets}

Let $\Delta$ consist of nonnegative real graph parameters $\phi$
normalized to one on a single vertex, additive on disjoint unions,
multiplicative on strong products, and monotone under complement
homomorphisms. The last condition means that a homomorphism
$\overline G\to\overline H$ implies $\phi(G)\le\phi(H)$.
Such a homomorphism sends distinguished pairs to distinguished
pairs. In particular
\[
 1\le\alpha(G)\le\phi(G)\le |V(G)|
\]
by using edgeless graphs. Endow $\Delta$ with the topology of
pointwise convergence. It is compact as a closed subspace of the
product of these compact intervals over isomorphism types. The
Lov\'asz number and the fractional Haemers bounds are examples of
such parameters \cite{Zuiddam}.

Zuiddam's duality theorem \cite{Zuiddam} gives
\begin{equation}\label{duality}
 \Th(G)=\min_{\phi\in\Delta}\phi(G).
\end{equation}
Thus a small capacity forces a point of $\Delta$ giving a small
value. Our next result forces prescribed intersections of the sets
of such points. It refers only to the intersection pattern, with no
assumption on the topology of the individual intersections.

\begin{theorem}\label{nerve}
Let $\mathcal K$ be a finite abstract simplicial complex on vertices
$1,\ldots,s$, with $s\ge1$, and let $A>1$. There are connected
diameter-two graphs $Y_1,\ldots,Y_s$ and $b>1$ such that the open
subsets of $\Delta$ given by
\[
 U_i=\{\phi\in\Delta:\phi(Y_i)< b\}
\]
satisfy
\[
 \bigcap_{i\in S}U_i\ne\varnothing
 \quad\Longleftrightarrow\quad S\in\mathcal K
 \qquad(\varnothing\ne S\subseteq\{1,\ldots,s\}).
\]
Moreover $\tv(Y_i)\ge A b$ and $\Hi(Y_i)\ge A b$ for every $i$.
\end{theorem}
\begin{proof}
Use $E=\{0,1\}^s$ and let $\mathcal N$ be the family of minimal
nonfaces. Identify $S$ with its indicator $\one_S$. Put
\[
 g(n)=\max\left\{\sum_{D\in\mathcal N}z_D:
    \sum_{D\in\mathcal N}z_D\one_D\le n,\ z_D\ge0\right\}.
\]
If there are no nonfaces the value is zero. This is a rational
nonnegative table bounded by $|n|$. Combining optimal packings for
$v$ with weights $\lambda_v$ yields a feasible packing for $n$
whenever $\lambda\in\cP(n)$. Hence \eqref{frac} holds.
For a face the value is zero because no nonface is contained in
it. For a nonface the value is at least one.

Take $f=0$, $u(n)=|n|$, $P_0=\varnothing$ and
$h_\star=(1,\ldots,1)$ for characteristic zero. The construction
in Section~\ref{realization} realizes these targets with theta
also converging to the default row. Write $D_0$ for the common
denominator and $t$ for the alphabet size of the construction.
For any sufficiently accurate member, put
$b=t^{D_0/(2s)}$. Each face product has capacity less than $b$
by convergence, and each nonface product has capacity at least
$t^{D_0}$ by the lower bound in \eqref{Pb}. The individual theta
and optimized field bounds are at least
$t^{D_0(1-\eta)}$, which exceeds $Ab$ for large $t$.

For a nonempty face use a minimizing point in \eqref{duality} for
the product on that face. All factors are at least one, so the
point belongs to every indicated $U_i$. For a nonface a point in
the intersection would give a product smaller than
$b^{|S|}\le t^{D_0/2}$, contradicting the capacity bound.
\end{proof}

Let $\mathcal F$ denote the set consisting of $\tv$ and all
fractional Haemers bounds. Every $U_i$ above misses even the
pointwise closure of $\mathcal F$, since evaluation on $Y_i$ is
continuous. Taking the complex with only singleton nonempty faces
gives arbitrarily many pairwise disjoint nonempty open sets in
$\Delta\setminus\overline{\mathcal F}$. In particular the latter
space has infinitely many points. Taking instead all subsets of
size at most $q$ produces a family in which any $q$ sets meet
and no $q+1$ do. Thus no finite Helly number controls these
particular spectral sublevel sets, even under a uniform separation
from all the listed bounds.

\subsection{A geometric formulation of near minimizers}

Duality also gives a direct interpretation of the supporting rows
of a prescribed capacity table. For a family $X$ and a scale
$D>0$ define the compact set
\[
 S(X,D)=\{D^{-1}(\log\phi(X_1),\ldots,\log\phi(X_s)):
                      \phi\in\Delta\}.
\]
Then
\begin{equation}\label{supportspec}
 D^{-1}\log\Th(X(n))=\min_{a\in S(X,D)}a\cdot n.
\end{equation}
For a table $g$ satisfying the fractional rule, write
\[
 K_g=\{a\in\RR_+^s:a\cdot v\ge g(v)\text{ for all }v\in E\}.
\]
The following strengthening concerns all schedules at once.

\begin{proposition}\label{convex}
For each rational such $g$ there are graph tuples $Y$ and scales
$D\to\infty$ with positive errors $\eps\to0$ such that
\[
 K_g+\eps\one\ \subseteq\
 \operatorname{conv} S(Y,D)+\RR_+^s\ \subseteq\ K_g,
\]
where $\one$ is the vector of ones. One may force every member of
$\mathcal F$ to have all its normalized coordinates at least any
prescribed positive constant.
\end{proposition}
\begin{proof}
Use $f=0$, a sufficiently large common constant $M$ as every
coordinate of the default row, and $u(n)=M|n|$. If the desired
lower bound is $C$, take $M>2C$ as well. After clearing denominators
take $D$ equal to that denominator times $\log t$.
Proposition~\ref{uniform} and its interpretation after
\eqref{read} show that
\begin{equation}\label{allsupport}
 \min_{a\in K_g}a\cdot n
 \le D^{-1}\log\Th(Y(n))
 \le \min_{a\in K_g}a\cdot n+\eps|n|
\end{equation}
for all $n\in\NN^s$. Indeed the packing extension of $g$ is dual
to the minimum over $K_g$ for any resource vector. One may take
$\eps=\xi$ before division by the denominator. The lower bound
on $\mathcal F$ follows from Lemma~\ref{rows}.

By \eqref{supportspec} the right inclusion follows already from the
lower inequalities for $v\in E$. The middle set is closed since
the convex hull of a compact set in finite dimensions is compact.
If $x\in K_g+\eps\one$ were outside it, strong separation would
give a nonzero $n\in\RR^s$ with
\[
 n\cdot x<\min_{a\in S(Y,D)}n\cdot a.
\]
The separator must be nonnegative because the set contains every
positive coordinate ray from each point. The strict inequality
persists under small perturbations of $n$ since $S(Y,D)$ is compact.
Approximate within the nonnegative orthant by a rational direction
and clear its denominators. This contradicts the upper inequality
in \eqref{allsupport}.
\end{proof}

Only the convex hull enlarged by nonnegative coordinate directions
is determined by the product experiments. For instance a supporting
face may contain several different spectral points. The proposition
makes no selection of a single parameter that minimizes all
objectives at once.

\subsection{Linear broadcasting}

For the undirected index coding problem associated with $G$, give
each vertex an independent $d$-vector over $F$. The receiver at
$x$ knows all vectors at its neighbors, wants its own vector, and
observes the same linear broadcast as every other receiver. This
convention uses $G$ itself as side-information graph. The scalar
minimum rank formulation goes back to Bar-Yossef, Birk, Jayram and
Kol \cite{BY}. We spell out the vector form to clarify the meaning
of the field optimization.

\begin{proposition}
The least broadcast length in field symbols equals the least rank
of a $d$-representation of $G$ over $F$. The infimum of the rate
per message coordinate over all block sizes and fields equals
$\Hi(G)$.
\end{proposition}
\begin{proof}
Given a matrix, broadcast a basis of its row space applied to the
concatenated message. Receiver $x$ can recover its block of output,
subtract known neighboring contributions and read its own vector
using the identity block. Conversely write $T$ for a linear
encoder and $N_x$ for the projection onto known inputs. If recovery
is possible on every input, the kernel of $(T,N_x)$ is contained
in the kernel of the desired projection $P_x$. Hence
$P_x$ factors linearly through the image of $(T,N_x)$ even if the
given decoder was nonlinear. Extend the factor to the entire target
by choosing a basis. We obtain $P_x=A_xT+B_xN_x$. Stacking
the blocks $A_xT$ gives a fitting matrix of rank at most the
broadcast length. The infimum statement follows by definition.
\end{proof}

In Theorem~\ref{gap} even this optimized linear broadcast rate
is at least $N^{1-o(1)}$ while the graph has zero-error capacity
$N^{o(1)}$. These refer to two tasks on the same graph. The
comparison does not bound the gain of nonlinear over linear
index codes.

\section{Exact mixed products}\label{exact}

We turn to a different realization problem. The common scaling in
Theorem~\ref{main} is well suited to separating universal
inequalities, but independent rounding errors can obscure attainment.
Here we permit a common factor per channel use in exchange for exact
control of prescribed capacities. We will then adapt the same
construction to simultaneous finite and asymptotic values.

\begin{theorem}[Exact lower envelopes]\label{envelope}
Given $A=(a_{ji})\in\QQ^{m\times s}$, $m,s\ge1$, put
\[
 h(n)=\min_{1\le j\le m}a_j\cdot n,\qquad n\in\NN^s.
\]
There exist connected graphs $X_1,\ldots,X_s$ of diameter two
and a common integer $R>1$ such that simultaneously for every $n$,
\begin{equation}\label{envelopeeq}
 R^{|n|}2^{\lfloor h(n)\rfloor}\le
 \alpha(X(n))\le \Th(X(n))=R^{|n|}2^{h(n)}.
\end{equation}
Any common positive denominator of the entries of $A$ gives a
power at which every product attains capacity.
\end{theorem}

The entries of $A$ may be negative. They describe the logarithm of
the capacity after subtracting $|n|\log R$. If $h(n)$ is an integer,
\eqref{envelopeeq} gives the exact independence number. If $h(n)$ is
a nonintegral rational, then $2^{h(n)}$ is irrational by unique
factorization, so the product cannot attain capacity in one use.
Thus the condition $h(n)\in\mathbb Z$ characterizes attainment for
this family.

\subsection{A weighted bound for joins}

Fix finitely many labelled parts $B_j$, each a graph, and positive
real numbers $p_j$ called prices. A price assignment is admissible
when for every $c\in\NN^r$, where $r$ is the number of parts,
\begin{equation}\label{price}
 \alpha\left(\prod_{j=1}^r B_j^{c_j}\right)
                  \le\prod_{j=1}^r p_j^{c_j}.
\end{equation}
This automatically bounds the capacity of every product by
taking powers. If two assignments are admissible, so is their
coordinatewise weighted geometric mean with any weight in $[0,1]$.
A disjoint union of $b$ labelled copies of a part can be priced
at $b$ times the price of the part, by splitting each code according
to all copy labels.

\begin{lemma}[Weighted join bound]\label{weighted}
Make a product of joins of parts with an admissible assignment.
At each position the join may contain any nonempty subcollection.
For a code $C$ write $j_i(w)$ for the part chosen by word $w$ in
position $i$. Then
\begin{equation}\label{joinineq}
 \sum_{w\in C}\prod_i p_{j_i(w)}^{-1}\le1.
\end{equation}
In particular a join may be priced at the maximum of its part
prices in every such product.
\end{lemma}
\begin{proof}
Let the product length be $n$. Take $h$ repetitions of $C$, so
the left side to the $h$th power is the same weighted sum over
the concatenated code. Group its words by counts $c_j$ of the
parts in all $nh$ positions. There are at most $(nh+1)^r$ classes.

In one class of size $M$, ignore all types with $c_j=0$. For
each remaining type create $nh$ slots, one per position. Each
word places its entry in the slot of the chosen part and leaves
the other slots there blank. Any two words are distinguished in
a slot where both have entries, because all distinct parts in
a join have every cross edge.

Choose an integer $b\ge2$ with $bc_j\ge nh$ for every used part.
Pad the slots of type $j$ with extra blanks to reach $bc_j$ slots.
Write $U=\prod_j B_j^{c_j}$. Concatenate $\ell$ class words and
fill all blank slots in order within each type using an optimal
code for $U^{(b-1)\ell}$. The count of blanks per type is exactly
$(b-1)c_j\ell$, independently of the chosen words. Distinct outer
words remain distinguished in a jointly occupied slot. Identical
outer words have the same blank pattern and permit all distinctions
of the filling code. Reordering coordinates therefore gives
\[
 M^\ell\alpha(U^{(b-1)\ell})\le\alpha(U^{b\ell}).
\]
Take $\ell$th roots and limits with $b,h$ fixed. Since
$\Th(U)\ge1$, cancellation yields
\[
 M\le\Th(U)\le\prod_j p_j^{c_j}.
\]
Thus each count class contributes at most one to the weighted
sum on the repeated code. Taking $h$th roots of $(nh+1)^r$ and
letting $h$ tend to infinity proves \eqref{joinineq}. The final
assertion follows by using the largest possible price at every
position.
\end{proof}

The distinction between a disjoint union and a join is useful here.
A disjoint copy label contributes directly to the size of a code.
In a join, choosing different parts cannot itself distinguish two
words. Nevertheless a sum over complete part patterns would be too
costly because their number can grow exponentially. Lemma~\ref{weighted}
replaces this sum by a polynomial count of classes and retains
word-dependent prices.

\subsection{A family of complementary pairs}

For any positive integer $m$ we need complementary pairs $(G_j,H_j)$
with prices which can vary independently in a neighborhood, while
a product pairing every $G_j$ with $H_j$ always meets its price.
The underlying orthogonality graphs and Hadamard constructions are
related to those used in \cite{BBLPS}. We give the graph and
rank argument explicitly.

Choose an odd prime $p\equiv1\pmod4$, let $q=p^2$, $N=4q$, and take
binary strings of length $N$ of even weight, identifying a word
with its complement. The number of classes is $t=2^{N-2}$.
Join two classes in $G$ when their distance is $2q$, a condition
independent of representatives. Write $H$ for its complement.
Translation by even strings is transitive and preserves this graph.
Set
\[
 a=\sum_{\substack{0\le i\le q-1\\i\ {\rm even}}}\binom Ni,
 \qquad b=N.
\]

\begin{lemma}\label{had}
The graph $G$ has an independent set of size $a$ and a scalar
representation of rank at most $a$ in characteristic $p$.
The graph $H$ has an independent set of size $b$ and a scalar
representation of rank at most $b$ in every odd characteristic
different from $p$.
\end{lemma}
\begin{proof}
All even strings of weight at most $q-1$ are in distinct classes.
Distances between them are at most $2q-2$, so they form the
independent set of $G$. At even distance $u$ between representatives,
divisibility by the odd number $q$ means
$u\in\{0,2q,4q\}$. The endpoints mean the same class. Thus
$\one_{q\mid u}$ fits $G$. In characteristic $p$ it is
$\binom{u-1}{q-1}$ by the coefficient argument of
Section~\ref{partition}.

For fixed row take the column word as a sign vector
$y\in\{-1,1\}^N$. Each mismatch indicator is affine linear in
one sign since the characteristic is odd. The coefficient argument
gives a representing polynomial in $y$ of degree at most $q-1$.
The value on the full sign cube is unchanged by $y\mapsto-y$,
since the distance changes from $u$ to $4q-u$. Average the
polynomial with its negated-input version and reduce by $y_i^2=1$.
Only squarefree even monomials remain. Their number is $a$.
Restricting to one representative of each class cannot raise rank.

For $H$ take the Gram matrix of sign representatives divided by
$N$ in any odd characteristic different from $p$. The scalar
$N$ is invertible and the sign inner product at distance $2q$
is zero. This is a scalar representation of rank at most $N$.

For the independent set we use the existence of a Hadamard matrix
of order $4p^2$ for prime $p\equiv1\pmod4$, due to Xia and Liu
\cite{XL}, in the form of \cite[Theorem~2.4]{BBLPS}.
Normalize its first row to all ones by column sign changes.
Every other row has exactly $2q$ negative entries and all pairs
have distance $2q$. They thus give $N$ distinct classes and are
independent in $H$.
\end{proof}

\begin{lemma}[Simultaneous prices]\label{prices}
Choose pairs from distinct primes $p_j$ as above, with corresponding
$t_j,a_j,b_j$. For each odd prime $\ell$ the following prices are
admissible simultaneously.
\[
\begin{array}{lcc}
\toprule
 &G_j&H_j\\
\midrule
 \ell=p_j&a_j&t_j/a_j\\
 \ell\ne p_j&t_j/b_j&b_j\\
\bottomrule
\end{array}
\]
\end{lemma}
\begin{proof}
Use characteristic $\ell$ for every position where
Lemma~\ref{had} supplies a rank certificate. For any other
position take the independent set in the complementary graph
from that lemma. It is a clique in this graph. Restrict the
position to a uniformly random translate of this clique, independently
over the uncertified positions. By transitivity each letter
survives with probability equal to the reciprocal of the displayed
price. All surviving words must be distinguished on the remaining
positions since a clique supplies no distinction. Projection is
injective, and a tensor product of the scalar fitting matrices
bounds the number of projected words by the product of the
certified prices. Take expectations and divide by the product
of survival probabilities.
\end{proof}

The product of the prices in each pair is always $t_j$. This is
attained by the diagonal code in $G_jH_j$ since a distinct pair
of letters is an edge of exactly one graph. Thus in any product
with matching multiplicities of each pair, the full price is
attained by independent diagonal codes.

\subsection{Continuous variation of prices}

We may arrange $t_j/(a_jb_j)>2^D$ for any fixed $D>0$ by taking
large distinct primes. Indeed
\[
 a\le 3^{N/4}(1+1/3)^N,\qquad 3^{1/4}(4/3)<2,
\]
using the binomial sum weighted by $3^{-i}$. Since $t=2^{N-2}$
and $b=N$, the ratio grows exponentially in $N$. There are
arbitrarily large primes congruent to one modulo four. Given a
finite list, take an odd prime divisor of one plus the square of
twice the product of the list. It is new and $-1$ has a square
root modulo it, so its multiplicative group contains an element
of order four.

For $x\in\RR_+^m$ put
\begin{equation}\label{coordinateprice}
 p_x(G_j)=(t_j/b_j)2^{-x_j},\qquad
 p_x(H_j)=b_j2^{x_j}.
\end{equation}
The origin comes from an unused odd prime, and on the $j$th axis
the assignment at $\log(t_j/(a_jb_j))e_j$ comes from $p_j$.
The logarithms of the prices are affine in $x$. Geometric
interpolation therefore makes \eqref{coordinateprice} admissible
throughout
\[
 x_j\ge0,\qquad\sum_j x_j\le D.
\]
This interpolation takes place in inequalities for ordinary code
sizes. No graph parameter with nonintegral characteristic is used.

For $v\in\mathbb Z^m$ define the graph
\[
 B_v=\prod_j H_j^{\max(v_j,0)}G_j^{\max(-v_j,0)}.
\]
Its price satisfies $p_x(B_v)=p_0(B_v)2^{v\cdot x}$, where
$p_0(B_v)$ is rational. More generally fix an integer point
$x_*$ in the simplex. For any finite collection of pairs
$(v,k)$ with $k\in\mathbb Z$, choose a common integer $R>1$
large and divisible enough that
\[
 \frac{R2^k}{p_{x_*}(B_v)}
\]
is an integer at least two for every pair. Taking this many
disjoint copies of $B_v$ gives a part with price
\begin{equation}\label{offer}
 R2^{k+v\cdot y}\qquad(x=x_*+y).
\end{equation}
For a selection of parts with $\sum v=0$ the product of their
prices is attained. To see this, first fix the copy labels.
After permuting factors, every complementary pair occurs with
matching counts. Use diagonal codes on the matched pairs.
All copy-label patterns can be used at once since distinct copies
are disjoint components within a part.

\subsection{Proof of Theorem~\ref{envelope}}

To avoid confusion with the numbers $a_j$ of Lemma~\ref{prices},
return now to the notation $a_{ji}$ for the entries of the given
matrix. Let $L$ be any common positive denominator. Choose an
integer $K>1+\max |a_{ji}|$ and put $B=2LK$. Take the simplex
of admissible prices above with $D=1$ and use $x_*=0$.

For channel $i$ form the join of the parts \eqref{offer} indexed
by all independent integer choices
\[
 -K\le k\le K,\qquad 0\le d_j\le B\quad(1\le j\le m),
\]
using
\[
 v_j=L(a_{ji}-k)-d_j.
\]
The common $R$ can be taken across all channels because there are
only finitely many choices. At a given point $x=e_j/L$ the price
of every such part is
\[
 R2^{k+v_j/L}=R2^{a_{ji}-d_j/L}\le R2^{a_{ji}}.
\]
Apply Lemma~\ref{weighted} to all products, including repetitions.
Minimizing over rows gives
$\Th(X(n))\le R^{|n|}2^{h(n)}$.

For a nonempty schedule choose the $|n|$ integers $k$ to sum to
$\lfloor h(n)\rfloor$. The possible sums fill the entire integer
interval $[-K|n|,K|n|]$, which contains the desired value.
Independently for each $j$, make the corresponding $d_j$ values
sum to
\[
 L(a_j\cdot n-\lfloor h(n)\rfloor).
\]
This is a nonnegative integer bounded by $2LK|n|$ by the choice
of $K$, hence it can be distributed among the positions.
The total vector $v$ is now zero. The chosen parts alone admit a
code attaining their product of prices at zero. Their induced
inclusion gives the lower estimate in \eqref{envelopeeq}.
At $Ln$ there is no rounding loss because $Lh(n)$ is integral.
Taking $L$th roots gives equality for capacity. The zero
schedule is immediate. Each join has at least two parts and a
part containing two disjoint copies, giving connectedness and
diameter two. This proves the theorem.

\subsection{Which rows are attained by spectral points?}

For the tuple from Theorem~\ref{envelope} let
\[
 S=\{(\log\phi(X_i)-\log R)_{i=1}^s:\phi\in\Delta\},
 \qquad K=\operatorname{conv}\{a_1,\ldots,a_m\}+\RR_+^s.
\]
Then
\begin{equation}\label{hulleq}
 \operatorname{conv} S+\RR_+^s=K.
\end{equation}
Indeed the minimum of the functional $z\mapsto n\cdot z$ on
either side is $h(n)$ for every nonnegative integer $n$, by
\eqref{duality} and \eqref{envelopeeq}. Scaling gives equality for
rational nonnegative directions and continuity for real ones. Both
minima are continuous on this orthant since one may minimize over
compact sets before adding the orthant. Both sets in \eqref{hulleq}
are closed, convex and stable under addition of the orthant.
Separating a point of one from the other, if possible, would yield
a nonnegative direction with unequal minima.

In particular each vertex $a$ of $K$ belongs to $S$ itself. Write
$a$ as a convex combination of points of $S$ plus a vector
$y\in\RR_+^s$. If $y\ne0$ then $a-y$ and $a+y$ are two distinct
points of $K$ with midpoint $a$. If $y=0$, extremality forces every
point in the combination with positive coefficient to equal $a$.
Thus a single spectral point takes the values $R2^{a_i}$ on all
the graphs. This statement concerns each vertex separately.

For instance take two rows $(0,k)$ and $(k,0)$ with $k>0$.
There are spectral points attaining the two opposite value pairs
$(R,2^kR)$ and $(2^kR,R)$. Every point satisfies
$\phi(X_1)\phi(X_2)\ge 2^kR^2$. The individual minima both equal
$R$, but the two minimizing sets are disjoint. Equation
\eqref{hulleq} alone leaves open whether a point attains the
geometric midpoint of the two pairs. The polynomial formula below
will imply that it does.

\section{Exact joint tables after a linear shift}\label{exactjoint}

The preceding lower envelope construction treats all schedules,
but the independence numbers are forced to be near the capacities.
On a fixed finite window we can instead prescribe the two tables
jointly. The proof combines the lists in Section~\ref{realization}
with the weighted join bound. Whole lists will be recognized by
a system of integer equalities. A collection violating one of the
equalities is allowed in a code, but it incurs a large weight in
at least one of finitely many converse inequalities.

\begin{theorem}\label{joint}
Let $E\subseteq\NN^s$ be finite and downward closed and contain
all unit vectors. Let $f:E\to\mathbb Z$ and $g:E\to\QQ$ vanish at
zero. They may have negative entries. Assume the following conditions.
\begin{enumerate}
\item $f\le g$ and $f$ satisfies \eqref{int}.
\item For $n\in E$ and $\lambda\ge0$ indexed by $E^+$,
\begin{equation}\label{eqpack}
 \sum_v\lambda_v v=n\quad\Longrightarrow\quad
       \sum_v\lambda_v g(v)\le g(n).
\end{equation}
\end{enumerate}
There are connected graphs $Z_i$ of diameter two and an integer
$R>1$ such that for all $n\in E$,
\begin{align}
 \alpha(Z(n))&=R^{|n|}2^{f(n)},\label{exactalpha}\\
 \Th(Z(n))&=R^{|n|}2^{g(n)}.\label{exactcap}
\end{align}
For every schedule $n\in\NN^s$ we have
\[
 \Th(Z(n))=R^{|n|}2^{\widehat g(n)},\qquad
 \widehat g(n)=\max_{\lambda\ge0,\ \sum_v\lambda_v v=n}
                               \sum_v\lambda_v g(v).
\]
All products attain their capacities at one common positive power.
\end{theorem}

The equality in the resource constraint is important because of
the signed values. For nonnegative tables, adding unit vectors
recovers the inequality version as before. In particular this
theorem is an exact analogue of the $(f,g)$ projection of
Theorem~\ref{main}, with a linear shift which can depend on the
whole input. It makes no assertion about the field values of the
resulting graphs.

\subsection{Witnesses for complete lists}

Choose a positive integer $T$ clearing the denominators of $g$
and larger than $1+\max_{n\in E}|n|$. Make short and long lists
as in Section~\ref{realization}. Write $u^a$ for the multiplicity
vector of list $a$, and $r_a$ for its total reward. Thus for each
$v\in E^+$ the pairs are
\[
 (v,f(v)),\qquad (Tv,Tg(v)).
\]
Assign an integer $k_{ab}$ to each role, summing to $r_a$ in a
list. For example put the entire reward on its first role. Fix an
integer $K\ge1$ bounding all $|k_{ab}|$ and $|f(n)|$.

For each list of length $d_a=|u^a|$ introduce $d_a-1$ separate
coordinates. Use disjoint coordinate blocks for the different lists.
Their total number
\[
 D=\sum_a(d_a-1)
\]
is positive since the long lists have length at least two. Write
$e_{ab}$ for the unit vector of the coordinate for role $b<d_a$
in list $a$. Give each role an integer vector
\[
 v_{ab}=e_{ab}\quad (b<d_a),\qquad
 v_{a,d_a}=-\sum_{b<d_a}e_{ab}.
\]
For a singleton list the only vector is zero.

A selection of roles, with repetitions, has total vector zero if
and only if for each $a$ all its role counts equal the count of
its last role. Indeed the coordinate $(a,b)$ measures exactly
that difference. Thus a zero total decomposes into whole lists
with no unused positions. In a schedule $n\in E$ no long list
can be present, and the sum of the rewards is at most $f(n)$
by \eqref{int}. There is a zero-total selection with reward $f(n)$
using the short list based on $n\ne0$. The empty schedule has
the corresponding empty selection.

\subsection{Prices supporting the asymptotic table}

The dual polyhedron for $\widehat g$ is
\[
 \mathcal D=\{a\in\RR^s:a\cdot v\ge g(v)\quad (v\in E^+)\}.
\]
There are no sign constraints on these rows because the resource
constraints are equalities. Each $a_i$ is bounded below by $g(e_i)$.
The polyhedron is nonempty, rational, and contains no line.
For every $n\in\NN^s$ the primal is nonempty by the unit vectors
and compact since $\sum_v\lambda_v\le|n|$. Hence
\[
 \widehat g(n)=\min_{a\in\mathcal D}a\cdot n
              =\min_{a\in\mathcal V}a\cdot n,
\]
where $\mathcal V$ is the finite set of vertices of $\mathcal D$.
The second equality follows from attainment and the existence
of a vertex in every nonempty face of a pointed polyhedron.
Alternatively translate the coordinate lower bounds to zero and
take an optimal basic solution. By \eqref{eqpack} the values on
$E$ agree with $g$.

For each $a\in\mathcal V$ we require a vector $y(a)\in\RR^D$
with
\begin{equation}\label{roleprices}
 k_{\ell b}+v_{\ell b}\cdot y(a)\le a_{i(\ell,b)}
                          \qquad\text{for every role }(\ell,b).
\end{equation}
Here the letter $\ell$ indexes lists to avoid collision with the
supporting row. This system is solvable independently within each
list. For $b<d_\ell$ put
\[
 y(a)_{\ell b}=a_{i(\ell,b)}-k_{\ell b}.
\]
The inequality on the last role reduces to
$r_\ell\le a\cdot u^\ell$. This holds by the definition of
$\mathcal D$ for long lists and by $f\le g$ for short lists.
It includes the case of a single role.

\subsection{A finite family of prices}

Take an integer $M$ large enough that
\begin{equation}\label{M}
 M\ge \max_{a\in\mathcal V}\|y(a)\|_\infty,\qquad
              2^M> 2D\,2^{K(T+1)}.
\end{equation}
Using $D$ complementary pairs choose the prices of
Section~\ref{exact} on the simplex with sum at most $2DM$.
The point $x_*=(M,\ldots,M)$ and the full box
$x_*+[-M,M]^D$ lie in this simplex. For each role make a part
as in \eqref{offer} with data $(v_{\ell b},k_{\ell b})$, with
a common $R$ across all roles. Thus the price at $x_*+y$ is
\[
 R2^{k_{\ell b}+v_{\ell b}\cdot y}.
\]
Let $Z_i$ be the join of the parts belonging to channel $i$.
Each channel has a short and a long list for its unit vector,
so has at least two parts. Each part has at least two disjoint
copies by construction, giving diameter two.

Use \eqref{roleprices} and Lemma~\ref{weighted} at the point
$x_*+y(a)$ to obtain
\[
 \alpha(Z(n))\le R^{|n|}2^{a\cdot n}
                 \qquad(n\in\NN^s,\ a\in\mathcal V).
\]
Taking powers and minimizing over $a$ gives
$\Th(Z(n))\le R^{|n|}2^{\widehat g(n)}$.

For the matching lower bound, the maximizing weights in the
definition of $\widehat g(n)$ can be taken rational. Moreover there
is a common denominator $B$ valid for a choice at every integral
$n$. Indeed the resource matrix has the finitely many columns
$v\in E^+$ and rank $s$. Its nonsingular $s$-column bases have
nonzero integer determinants. Take the least common multiple of
the absolute determinants. An optimal basic solution for any
right side has denominators dividing this integer, by Cramer's
rule, including when some basic variables vanish.

Choose $B\lambda_v$ whole copies of the long list of type $v$.
This uses schedule $BTn$, with total reward
$BT\widehat g(n)$ and total vector zero. By the diagonal
construction for \eqref{offer} the selected product meets its
price at $x_*$. Thus
\[
 \alpha(Z(BTn))\ge R^{BT|n|}2^{BT\widehat g(n)}.
\]
This proves the capacity formula including the common attaining
power. The short lists alone give the lower bound in
\eqref{exactalpha}, again by a zero total vector.

\subsection{The exact finite upper bound}

Fix $n\in E$ and any code $C$ in $Z(n)$. Each word $w$ selects
a role at each position. Let $V(w)$ be its total vector and
$\kappa(w)$ the sum of its $k$ values. Average the inequalities
\eqref{joinineq} over the $2D$ points $x_*\pm M e_j$.
The resulting contribution of $w$ is
\[
 R^{-|n|}2^{-\kappa(w)}\frac{1}{2D}
       \sum_{j=1}^D\big(2^{MV_j(w)}+2^{-MV_j(w)}\big).
\]
If $V(w)=0$, the factor after $2^{-\kappa(w)}$ is one and
$\kappa(w)\le f(n)$ by the complete-list argument. Otherwise
some integer coordinate has absolute value at least one. The
averaged factor then exceeds $2^{K(T+1)}$ by \eqref{M}. Since
$\kappa(w)\le K|n|$ and $f(n)\ge-K$, we have in either case a
contribution at least $R^{-|n|}2^{-f(n)}$. Their sum is at most
one. Consequently
\[
 |C|\le R^{|n|}2^{f(n)},
\]
proving \eqref{exactalpha} and completing Theorem~\ref{joint}.

\subsection{Balanced comparisons and exact examples}

Call a linear combination
\[
 L(f,g)=\sum_{n\in E}\big(c_n f(n)+d_n g(n)\big)
\]
balanced when $\sum_n(c_n+d_n)n=0$. This makes the value
invariant under adding the same linear function of $n$ to both
tables. The shift in Theorem~\ref{joint} is such a function.

\begin{corollary}\label{balanced}
A balanced homogeneous linear inequality on the logarithms of
one-use and asymptotic code sizes holds for all graphs if and
only if it holds for every pair of real tables vanishing at zero
with $f\le g$, \eqref{int} and \eqref{eqpack}. Whenever it fails,
it fails for a tuple with one common power attaining the capacity
of every product.
\end{corollary}
\begin{proof}
Necessity of the table constraints for graph values follows from
Section~\ref{certs}. If a pair of tables violates the inequality,
approximate by a rational pair in this rational polyhedral cone.
The polytopes in \eqref{eqpack} have finitely many rational
vertices. Multiplying by one common positive denominator makes
$f$ integral and preserves strict violation. Theorem~\ref{joint}
produces the graphs. Balance cancels the common shift.
\end{proof}

For comparisons involving capacity alone it suffices to use the
listed nonzero schedules without their downward closure.
Indeed impose \eqref{eqpack} only on this list. Duality with
unrestricted supporting rows, exactly as above, gives one rational
row touching each prescribed rational value and dominating all
others. Even if the schedules do not span $\RR^s$, a dual optimum
exists by feasibility and boundedness of the packing optimum.
The minimum of these finitely many rows interpolates the table.
Scale to integral rows and apply Theorem~\ref{envelope}. In this
case every product in the counterexample attains capacity already
in one use.

\begin{example}[An exact failure of the one-use triangle inequality]
On the three-channel table from the introduction, use the first
two columns in Theorem~\ref{joint}. The fractional condition holds
because the capacity column is the maximum fractional packing of
pairs in the support, with weight one per pair. There are graphs
with
\[
 \alpha(X_i)=R,\qquad
 \alpha(X_iX_j)=2R^2\quad (i\ne j),\qquad
 \alpha(X_1X_2X_3)=2R^3.
\]
The capacities agree except at the triple among these schedules,
where the value is $2^{3/2}R^3$. The product of the three pair
independence numbers is twice the square of the triple independence
number. Replace both tables by $k$ times their values to make this
factor $2^k$. At the same time the asymptotic inequality
\eqref{triangle} remains an equality.
\end{example}

\begin{example}[Delaying attainment on one graph]
Take $s=1$, $E=\{0,\ldots,d\}$, $f(n)=0$ and $g(n)=kn$ with
positive integers $k,d$. There is a graph with
\[
 \alpha(Z^n)=R^n\quad(1\le n\le d),\qquad \Th(Z)=R2^k.
\]
A finite power attains capacity. Thus the prescribed initial window
looks exactly like that of an independent alphabet of size $R$.
The ratio between the eventual rate in multiplicative units and
the apparent rate can be made arbitrarily large. The construction
does not control the order of the graph relative to this ratio,
a different issue studied in \cite{ALpowers}.
\end{example}

\section{Graph polynomials and finite-length losses}\label{polynomial}

A nonzero polynomial with nonnegative integer coefficients can be
evaluated on graphs by disjoint union and strong product, with unit
the one-vertex graph. Evaluating on fixed graphs and then taking
capacity need not be the same as evaluating on the individual
capacities. Alon's union result \cite{Alon} and the treatment of
graph polynomials and nonattainment by Lavi and Sason \cite{LS}
give context. We derive a formula for all such polynomials on
the tuples of Theorem~\ref{envelope}. The formula also yields
prescribed polynomial rates of approach to capacity on connected
graphs.

\subsection{Simultaneous evaluation on a finite-dimensional domain}

For the matrix $A$ in Theorem~\ref{envelope} and the resulting $R$,
let
\[
 \Delta_m=\{\lambda\in\RR_+^m:\sum_j\lambda_j=1\},\qquad
 b_i(\lambda)=R2^{\sum_j\lambda_j a_{ji}}.
\]

\begin{theorem}\label{poly}
For every nonzero $P\in\NN[z_1,\ldots,z_s]$ the same graphs
$X_1,\ldots,X_s$ satisfy
\begin{equation}\label{polyvalue}
 \Th(P(X))=\min_{\lambda\in\Delta_m}
                   P(b_1(\lambda),\ldots,b_s(\lambda)).
\end{equation}
If $A$ is integral there is an exact formula at every length.
List the monomials, with repetitions according to their coefficients,
by exponent vectors $u_1,\ldots,u_q$. Put
$c_{jr}=R^{|u_r|}2^{a_j\cdot u_r}$. Then
\begin{equation}\label{wordsum}
 \alpha(P(X)^N)=\sum_{w\in\{1,\ldots,q\}^N}
                      \min_j\prod_{k=1}^N c_{j,w_k}.
\end{equation}
For rational $A$ the left side lies between one half and one times
the right side of \eqref{wordsum}.
\end{theorem}

The formula places the minimization outside a sum of monomial
values. In particular the optimizer may be an interior point of the
simplex even though every individual mixed product is minimized
at a vertex. The simplex here is explicit. The identity does not
require that every point of this simplex extend to a spectral point
with the indicated individual values.

\begin{proof}
Expansion of the strong power gives a disjoint union indexed by
words $w$. Different words have a coordinate in distinct summands,
so every two such components have no cross edge. Within the
component indexed by $w$ the graph is $X(\sum_k u_{w_k})$.
Add the independence numbers and apply \eqref{envelopeeq}.
The possible error is a single rounding of the total exponent
in each component. It is less than one bit per component and hence
costs at most a factor two in the sum. This proves \eqref{wordsum}
and its rational version.

For any $\lambda\in\Delta_m$ bound each minimum by its weighted
geometric mean. Summing over words gives the upper bound
\[
 \left(\sum_{r=1}^q\prod_j c_{jr}^{\lambda_j}\right)^N.
\]
The expression in parentheses is exactly
$Z(\lambda)=P(b_1(\lambda),\ldots,b_s(\lambda))$.
For the reverse bound take a minimizer $\lambda^*$ of $Z$, which
exists by compactness. Write $Z_*=Z(\lambda^*)$ and
\[
 p_r=\frac{\prod_j c_{jr}^{\lambda_j^*}}{Z_*}.
\]
This is a strictly positive probability vector. The directional
derivative of $Z$ at $\lambda^*$ toward the $j$th vertex of
$\Delta_m$ is nonnegative. Dividing that derivative by
$Z_*\ln2$ gives
\begin{equation}\label{deriv}
 \sum_r p_r\log c_{jr}
 \ge \sum_r p_r\sum_\ell\lambda_\ell^*\log c_{\ell r}
 =\sum_r p_r\log(p_r Z_*).
\end{equation}
The one-sided derivative suffices, even on the boundary.

For each $N$ choose integer counts $N_r=N p_r+O(1)$ summing to
$N$, by rounding down and distributing the remainder. Retain
only words with these counts. By the multinomial formula and
Stirling's estimate, the logarithm of their number divided by $N$
tends to
\[
 H(p)=-\sum_r p_r\log p_r.
\]
For each retained word the summand in \eqref{wordsum} has logarithm
divided by $N$ equal to
$\min_j\sum_r(N_r/N)\log c_{jr}$.
There are only finitely many rows, so the limit can be taken
inside this minimum. Equation \eqref{deriv} gives
\[
 \liminf_{N\to\infty}\frac1N\log\alpha(P(X)^N)
 \ge H(p)+\min_j\sum_r p_r\log c_{jr}\ge\log Z_*.
\]
The factor two for rational $A$ disappears in this limit.
\end{proof}

For the two rows $(0,k)$ and $(k,0)$ from Section~\ref{exact}, take
$P=z_1+z_2$ in \eqref{polyvalue}. The minimum is $2R2^{k/2}$ at equal
weights by the arithmetic--geometric mean inequality. A point minimizing
the spectral value of this union exists by \eqref{duality}. By
additivity it attains the same sum, and its product of values is at
least $2^kR^2$. Equality in the arithmetic--geometric mean inequality
forces both values to be $R2^{k/2}$, giving the claimed midpoint.

\begin{example}[An interior optimizer]
Take two rows $(1,-1)$ and $(-1,1)$ and $P=z_1+z_2$.
The individual capacities equal $R/2$. The right side of
\eqref{polyvalue} is the minimum of
\[
 R\big(2^{2t-1}+2^{1-2t}\big),\qquad 0\le t\le1,
\]
which is $2R$ at $t=1/2$. The exact count at length $N$ is
\[
 R^N\sum_{j=0}^N\binom Nj2^{-|2j-N|}.
\]
Replacing both rows by $k$ times themselves leaves the minimum
$2R$ in the new units, while the sum of the individual capacities
becomes $2R\,2^{-k}$. Here $R$ can depend on $k$. The distinction
between the two operations therefore persists by an arbitrarily
large factor.
\end{example}

\subsection{Exact polytopes of minimizing values}\label{polytope}

The midpoint observation extends to arbitrary rational polytopes.
We consider the values of the original spectral parameters on
ordinary finite graphs. This differs from the setting of the
probabilistic refinements studied by Vrana \cite{Vrana}, which
introduce distributions on the vertices.

\begin{theorem}\label{polyface}
Let $P\subset\RR^s$ be a nonempty polytope with rational vertices.
There are connected graphs $X_1,\ldots,X_{s+1}$ of diameter two
and an integer $R>1$ with the following property. Put
$W=\prod_{i=1}^{s+1}X_i$ and let
$\Delta_W=\{\phi\in\Delta:\phi(W)=\Th(W)\}$. Then
\[
 P=\{(\log(\phi(X_i)/R))_{i=1}^s:\phi\in\Delta_W\}.
\]
One may take $\Th(W)=R^{s+1}$.
\end{theorem}

\begin{proof}
If $v_j$ are the vertices of $P$, take the rows in
Theorem~\ref{envelope} to be
\[
 a_j=(v_j,-\sum_{i=1}^s v_{ji}).
\]
Their convex hull $P'$ lies in the hyperplane with coordinate
sum zero and projects to $P$ on the first $s$ coordinates.
The capacity formula at the all-ones direction gives the asserted
value for $W$. By \eqref{hulleq} the vector
\[
 z(\phi)=(\log(\phi(X_i)/R))_{i=1}^{s+1}
\]
belongs to $P'+\RR_+^{s+1}$ for every $\phi$. Membership of $\phi$
in $\Delta_W$ means that the coordinates of $z(\phi)$ sum to zero,
so then $z(\phi)\in P'$.

Conversely fix $z^*\in P'$. For nonnegative integer weights
$c_i$, not all zero, apply \eqref{polyvalue} to the linear polynomial
with these coefficients. By \eqref{duality} and additivity of the
spectral points,
\[
 \min_{\phi\in\Delta}\sum_i c_i 2^{z_i(\phi)}
       =\min_{z\in P'}\sum_i c_i 2^{z_i}.
\]
The common factor $R$ has been cancelled. Scaling gives the same
identity for rational weights. Both minima are continuous in the
weights by compactness, so we may take $c_i=2^{-z^*_i}$.

For any $z\in P'+\RR_+^{s+1}$ the arithmetic--geometric mean
inequality gives
\[
 \frac1{s+1}\sum_{i=1}^{s+1}2^{z_i-z^*_i}
 \ \ge\ 2^{\sum_i(z_i-z^*_i)/(s+1)}\ \ge\ 1.
\]
Equality throughout holds precisely at $z=z^*$, since all
differences must agree and sum to zero. The minimum on $P'$ is
attained at $z^*$. Compactness gives a minimizing spectral point
on the other side of the identity. It must have $z(\phi)=z^*$,
and consequently belongs to $\Delta_W$. Projection proves the
claim.
\end{proof}

For example with $P=[0,1]^s$ the values of the first $s$ graphs
range over the entire box $[R,2R]^s$ as one varies a minimizing
point of one product. The last value is then fixed by the product.
This is an exact image statement, with no closure or normalization
limit. It does not require the map from $\Delta_W$ to the box to
have a continuous section. In particular no inference about the
topological dimension of the domain is needed.

\subsection{A probabilistic representation}

We next use all sign vectors as rows. This makes the loss in an
individual component depend only on the distance of a random walk
from its starting point.

\begin{theorem}\label{walk}
For any finitely supported rational probability distribution on
$\mathbb Z^d$, $d\ge1$, let $S_n$ be the sum of $n$ independent
steps of this law, with $S_0=0$. There is a connected diameter-two
graph $F$ and a positive integer $B$ such that
\begin{equation}\label{walkexact}
 \alpha(F^n)=B^n\mathbb E\, 2^{-\|S_n\|_1}\qquad(n\ge0).
\end{equation}
If the step mean is zero then $\Th(F)=B$. If in addition the
differences of support points generate $\mathbb Z^d$, then, with
$\Sigma$ the step covariance matrix,
\begin{equation}\label{walkasymptotic}
 \alpha(F^n)\sim
 \frac{3^d B^n}{(2\pi n)^{d/2}\sqrt{\det\Sigma}}.
\end{equation}
\end{theorem}
\begin{proof}
List the steps as $v_i$ with probabilities $b_i/b$, where the
positive integers $b_i$ sum to $b$. Index rows by
$\sigma\in\{-1,1\}^d$ and columns by steps. Put
$a_{\sigma i}=\sigma\cdot v_i$. These entries are integral, and
for any choices of steps,
\[
 \min_\sigma\sigma\cdot\sum_k v_{i_k}
             =-\left\|\sum_k v_{i_k}\right\|_1.
\]
Apply Theorem~\ref{poly} with $P=\sum_i b_i z_i$. Every word
in the step indices occurs with multiplicity $\prod_k b_{i_k}$.
Thus \eqref{walkexact} holds for the disjoint union with $B=bR$.
Add one universal vertex. Lemma~\ref{univ} preserves the formula.
The graph has a nonedge since every component from
Theorem~\ref{envelope} does, so the diameter is two.

When the mean is zero, second moments give
$\mathbb E\|S_n\|_1\le\sqrt{dn\,\operatorname{tr}\Sigma}$.
Jensen's inequality applied to the convex function $2^{-x}$ yields
\[
 2^{-\sqrt{dn\,\operatorname{tr}\Sigma}}
       \le\mathbb E\,2^{-\|S_n\|_1}\le1.
\]
Taking $n$th roots proves the capacity claim. This part does not
require aperiodicity.

For the asymptotic estimate let
$\varphi(t)=\mathbb E\exp(\mathrm i\,t\cdot S_1)$ on the torus
$\RR^d/(2\pi\mathbb Z^d)$. Equality in the triangle inequality
for $|\varphi(t)|$ requires the phases for all support points
to be equal. By the difference hypothesis this happens only at
the origin of the torus. Similarly, a vector in the kernel of
$\Sigma$ gives a real linear functional constant on all support
points. It must vanish, proving positive definiteness.

In a small neighborhood of zero the finite support and zero mean give
\[
 \varphi(t)=1-\tfrac12 t^\top\Sigma t+O(\|t\|_2^3),\qquad
 |\varphi(t)|\le \exp(-c\|t\|_2^2)
\]
for some $c>0$. Outside this neighborhood the modulus is bounded
by a constant strictly below one by compactness. By orthogonality
of the integer characters,
\[
 \Pr(S_n=z)=\frac{1}{(2\pi)^d}\int_{[-\pi,\pi]^d}
       e^{-\mathrm i\, t\cdot z}\varphi(t)^n\,dt.
\]
The exterior contribution is exponentially small uniformly in $z$.
Inside the neighborhood substitute $t=y/\sqrt n$. For fixed $z$
the integrand converges to $\exp(-y^\top\Sigma y/2)$ and is bounded
in modulus by $\exp(-c\|y\|_2^2)$. Dominated convergence and the
Gaussian integral give
\[
 n^{d/2}\Pr(S_n=z)\longrightarrow
       (2\pi)^{-d/2}(\det\Sigma)^{-1/2}.
\]
The same majorant gives a uniform bound in $z$ and $n$. Multiply
by $2^{-\|z\|_1}$ and sum over $z$. The sum of these weights is
$(1+2\sum_{a\ge1}2^{-a})^d=3^d$, so a second dominated convergence
argument proves \eqref{walkasymptotic}.
\end{proof}

\subsection{A transcendental generating function at integer capacity}

For each coordinate take a step in $\{-1,0,1\}$ with probabilities
$1/4,1/2,1/4$, independently between coordinates. The differences
of support points include all unit vectors, the mean is zero and
$\Sigma=I_d/2$. Each coordinate after $n$ steps is a binomial
variable with parameters $2n,1/2$ minus $n$. The graph in
Theorem~\ref{walk} consequently satisfies
\begin{equation}\label{binomial}
 \frac{\alpha(F^n)}{B^n}
   =\left(4^{-n}\sum_{j=-n}^n
                2^{-|j|}\binom{2n}{n+j}\right)^d
   \sim\frac{3^d}{(\pi n)^{d/2}} .
\end{equation}
In particular no positive power attains capacity. Indeed at every
positive length there is positive probability of a nonzero walk
position, so the expectation in \eqref{walkexact} is strictly below
one. The capacity itself is the integer $B$.

\begin{corollary}
For even $d=2\ell\ge2$ in \eqref{binomial}, the ordinary generating
function $Q(z)=\sum_{n\ge0}\alpha(F^n)z^n$ is transcendental over
$\mathbb C(z)$.
\end{corollary}
\begin{proof}
If $Q$ were algebraic, then so would be
\[
 T(x)=\left(x\frac{d}{dx}\right)^{\ell-1} Q(x/B).
\]
Indeed substitution by $x/B$ preserves algebraicity, and in
characteristic zero implicit differentiation of a minimal polynomial
expresses the derivative in the same finite extension.

For large $n$ the coefficient of $x^n$ in $T$ is asymptotic to
$C/n$ with $C=3^d/\pi^\ell>0$ by \eqref{binomial}. Comparison
of the tail with the series for $-\ln(1-x)$ gives
$T(x)\sim C\ln(1/(1-x))$ as $x$ increases to one. To see this,
bound the coefficients past a fixed cutoff between
$(C-\eps)/n$ and $(C+\eps)/n$. The finite initial segment stays
bounded. Divide by the diverging logarithm and let $\eps$ decrease
to zero.

Suppose $\sum_{j=0}^m p_j(x)T(x)^j=0$ with polynomial coefficients,
not all zero. Remove the largest common power of $1-x$ and let
$j_0$ be the largest index whose resulting coefficient is nonzero
at one. Divide by $T(x)^{j_0}$. The lower terms tend to zero.
Each higher term also tends to zero since a positive power of
$1-x$ dominates any fixed power of a logarithm. The term at $j_0$
has a nonzero limit, a contradiction.
\end{proof}

The example separates two kinds of exactness. The exponential growth
rate is known and integral, whereas even the full sequence of
independence numbers need not have an algebraic generating function.
The exact mixed-product formula allows the loss to be studied
without comparing successive approximations to an unknown capacity.

\section{Several choices of allowed characteristics}\label{menus}

We return to the affine test and allow more than one rule for
choosing a field. For example, one experiment may allow only
odd primes in one residue class, another may allow all positive
characteristics, and a third may allow two specified characteristics.
Taking the infimum on a union amounts to a minimum of the separate
infima. A less immediate constraint comes from the specialization
of a rational rank certificate. This constraint persists even if
the allowed primes have density zero.

\subsection{Specialization at almost all primes}

For a graph $G$ let $H_0(G)=\Hf(G;\QQ)$ and
$H_p(G)=\Hf(G;\FF_p)$ at a positive prime $p$.

\begin{lemma}\label{tail}
For every finite graph $G$,
\[
 \limsup_{p\to\infty} H_p(G)\le H_0(G).
\]
In particular the infimum over any infinite set of primes is at
most $H_0(G)$.
\end{lemma}
\begin{proof}
For any $\eps>0$ choose a rational $d$-representation $M$ with
$\rank M/d\le H_0(G)+\eps$. Reduce the entries modulo every prime
avoiding their finitely many denominators. The diagonal and zero
conditions survive. Rank cannot increase since the minors of order
larger than $\rank M$ vanish over the rationals, and their reductions
still vanish. Thus for all but finitely many primes
\[
 H_p(G)\le\rank M/d\le H_0(G)+\eps.
\]
Allow $\eps$ to tend to zero.
\end{proof}

This lemma does not require a common block size for the sequence
of successively better approximations at zero. The exceptional
finite set may depend on the approximation. Nor is the exceptional
set uniform over a sequence of graphs, as the supporting-prime
construction in Section~\ref{realization} illustrates.

\subsection{A finite partition of the primes}

Partition the positive primes into finitely many singleton sets
with elements $p\in P_0$ and finitely many infinite classes
$C_1,\ldots,C_b$. Here $b\ge1$. There is no density hypothesis
on any class. In addition to $f,g$ on the given finite window
record
\[
 h_{0i}=\log H_0(X_i),\qquad h_{pi}=\log H_p(X_i)
                \quad(p\in P_0),
\]
and the functions
\[
 u_r(n)=\log\inf_{p\in C_r}H_p(X(n)),\qquad 1\le r\le b.
\]
The classes are fixed before choosing the graphs.

\begin{theorem}\label{class}
The closure of these tables under positive common rescaling is
given by the following rules.
\begin{enumerate}
\item All entries are nonnegative, and the functions on $E$ vanish
at zero.
\item $f$ satisfies \eqref{int}, and $g,u_1,\ldots,u_b$ satisfy
\eqref{frac}.
\item For every $n\in E$, $p\in P_0$ and $1\le r\le b$ the
applicable comparisons are
\[
 f(n)\le g(n),\qquad g(n)\le h_p\cdot n,\qquad
 g(n)\le u_r(n)\le h_0\cdot n.
\]
\end{enumerate}
The approximating graphs may be connected of diameter two and the
normalizing divisors may tend to infinity. The construction can
simultaneously make theta converge, in these units, to the row
$h_0$.
\end{theorem}

\begin{proof}
Necessity follows as for Theorem~\ref{main}, with the last upper
bound supplied by Lemma~\ref{tail} on the product $X(n)$.
For sufficiency take rational data. For each $r$ choose a supporting
row at every nonzero schedule for $u_r$ by Lemma~\ref{support}.
Assign each such row to a distinct prime in $C_r$ and add these
primes to $P_1$. The classes are infinite so this is possible even
if all the chosen primes are required to exceed a prescribed
threshold. Take $h_\star=h_0$. Clear a common denominator as
in Section~\ref{realization}.

All fixed rows, including these new ones, dominate $g$. Thus they
satisfy \eqref{budget}. Use the same lists and charges as before.
Choose every auxiliary prime in $C_1$ outside $P_1$, avoiding
any prescribed finite initial segment. Again there are enough
primes to give every selector $L$ fresh choices. The estimates
require only the list to be fixed when $k$ is sent to infinity.
The proof of Proposition~\ref{uniform} is unchanged, so we obtain
the target $f,g$. All individually prescribed rows converge by
\eqref{rowinterval}.

Fix $C_r$ and $n\in E$. If $p\in C_r$ received a supporting row,
its individual lower bound on the product is at least
$(1-\eta)u_r(n)$ in logarithms to base $t$. If it received no row,
the default or auxiliary lower bound gives
\[
 (1-\eta)h_0\cdot n\ge(1-\eta)u_r(n).
\]
Here is exactly where the specialization constraint enters the
construction. In either case the lower estimate is uniform over
the entire class. For $n\ne0$ the particular prime in $C_r$
supporting $u_r$ at $n$ supplies an upper estimate
$u_r(n)+|n|\gamma$. These two estimates prove convergence for
all classes. Rational approximation completes the proof.
\end{proof}

\begin{example}[Several disjoint prime sets]
Take any finite number of disjoint infinite classes partitioning
the primes and one graph. Choose $f(1)=g(1)=0$, $h_0=1$ and
arbitrary $\rho_r\in[0,1]$ as the targets $u_r(1)$. The fractional
conditions on $E=\{0,1\}$ are automatic. Thus the normalized best
field values on the different classes can be prescribed independently
in the whole interval below the characteristic-zero value. Every
fixed positive characteristic can at the same time converge to
the default by moving the supporting and auxiliary primes past
successively longer initial segments. This example permits a
prescribed discrepancy on primes in a sparse class even when the
individual prime limits agree everywhere.
\end{example}

\subsection{Overlapping allowed sets}

Consider now a finite family of nonempty sets of allowed
characteristics, each a subset of the positive primes together
with possibly zero. Each set defines a function on $E$, the
logarithm of the infimum over fields of those characteristics.
Refine the positive primes by the membership patterns in the
allowed sets. Split every finite nonempty cell into individual
primes. Include any additionally specified individual primes by
the same refinement. This gives the partition of
Theorem~\ref{class}, keeping also the cells outside all allowed
sets. Keep zero as a separate option.

For an allowed set $S$, form the list of expressions
\begin{equation}\label{menu}
 \{h_0\cdot n:0\in S\}
 \ \cup\ \{h_p\cdot n:p\in P_0\cap S\}
 \ \cup\ \{u_r(n):C_r\subseteq S\}.
\end{equation}
Each notation specifies inclusion of an expression only when its
condition holds. The required logarithm is the minimum of this list
by Lemma~\ref{primefield} and the partition. This gives a finite
test for the extended family.

\begin{corollary}\label{unions}
Given the finite refinement data above, the closure of the
rescaled visible tables with all specified allowed sets is a finite
union of rational polyhedral cones. Universal affine inequalities
on these coordinates are decidable by finitely many linear programs
for rational coefficients.
\end{corollary}
\begin{proof}
For every $S,n$ select one candidate expression in \eqref{menu}.
Append to the constraints of Theorem~\ref{class} the equality
between its value and the new visible variable, and require that
candidate to be at most every other expression for $S,n$. For a
fixed selection this gives a rational polyhedral cone. Its
projection onto the visible coordinates is a rational polyhedral
cone, hence closed. The union over all selections is finite.

Actual tables satisfy one of these systems, and so do limits by
closedness of the union. Conversely, lift a visible point to any
one feasible system. Theorem~\ref{class} supplies approximating
graphs for all the underlying variables. Taking the minimum of
finitely many values is continuous. Thus the new variables also
converge to their targets, even if the selected minimizer changes
under approximation. Use the affine test separately on each cone.
\end{proof}

This statement is conditional on having the finite refinement data.
It gives no decision procedure for whether an arbitrary program
enumerates a finite or infinite set of primes. For example, when
a set of allowed primes is given by an arbitrary enumeration,
even deciding whether it ever contains a second prime can encode a
halting question. Once the cell sizes for the finite cells and the
list of infinite cells are specified, no density estimates for
the latter are required.

\section{Examples of the test and remaining questions}

\subsection{A certificate involving two different packings}

Suppose $A,B,C$ are three graphs. The following bound allows the
choice of field to change from factor to factor on the right.
\begin{equation}\label{worked}
 \Hi(A^2 B^2 C)^2\ge
       \Hi(A^2 B)\,\Hi(AB^2)\,\Th(AC)\,\alpha(BC).
\end{equation}
Indeed the sum of resource vectors on the right is
$(2,1,0)+(1,2,0)+(1,0,1)+(0,1,1)=(4,4,2)$.
Raise the last two factors to the optimized parameter using the
pointwise order and apply the fractional packing rule with weights
one half. The coefficient two on the left is best possible if
the right side is kept fixed. To see this take all graphs edgeless
of the same order greater than one. All parameters in question
are then the full product of alphabet sizes, and equality holds.

The same inequality with every parameter replaced by $\alpha$
also holds, even though the fractional rule is unavailable.
Indeed
\[
 (2,1,0)+(0,1,1)=(2,2,1)=(1,2,0)+(1,0,1).
\]
Thus one can use two separate integral packings. The existence
of fractional weights in a certificate does not prove the need
for a fractional rule. In contrast the triangle example in
Section~\ref{exactjoint} lacks such a decomposition.

\subsection{Sharp failure on odd cycles of schedules}

Generalizing the triangle, let $s=2r+1\ge3$ graphs be arranged
cyclically and take $E=\{0,1\}^s$. Let $f(n)$ be the largest
size of a matching on the cycle induced by the support of $n$,
and let $g(n)$ be the corresponding fractional matching number.
Explicitly a variable on each edge is constrained to be nonnegative,
and its two incident vertex loads count against the respective
vertex capacities $n_i$. The objective is the total edge weight.
For $f$ use integer variables. Superadditivity for $f$ and fractional
packing for $g$ follow by adding the matching vectors, with weights
in the latter case. Thus $f\le g$ gives a valid joint table.

Each cycle edge has value one in both tables. The full cycle
has $f(\one)=r$, whereas $g(\one)=s/2$ by assigning half a unit
to every edge and summing the vertex constraints for the reverse
bound. By Theorem~\ref{joint} applied to the tables multiplied by
any positive integer $k$, we obtain
\[
 \frac{\prod_{i=1}^s\alpha(Z_iZ_{i+1})}
      {\alpha(Z_1\cdots Z_s)^2}
    =2^{k(s-2r)}=2^k,\qquad Z_{s+1}=Z_1.
\]
The same quotient for capacity is exactly one. For every proper
subset of the vertices of the cycle, the induced graph is a
disjoint union of paths. On a path with $m$ vertices the integral
value is $\lfloor m/2\rfloor$, attained by alternating edges.
The even-numbered vertices cover every edge, giving the same
upper bound on the fractional packing. Hence on every proper
subfamily in this zero-one window the one-use and asymptotic
values agree exactly. The loss requires all channels.

\subsection{Boundaries of the characterization}

There are at least three extensions for which the constructions
here do not provide a complete answer.

\paragraph{Theta and characteristic zero.}
The proof gives a common limiting default row for the two parameters.
To prescribe them separately one needs examples in which one row
is forced high while the other stays low, with enough control to
place the examples inside the list construction. Comparing a single
entry on two graphs would not suffice for that purpose. The proof
would need upper bounds compatible with all the prescribed positive
characteristics and lower bounds persisting in the presence of
the other parts.

\paragraph{Order as a coordinate.}
The normalized realization theorem does not control graph orders
by a prescribed extra row. For any product $GH$ we have
\[
 \alpha(GH)\le |V(G)|\alpha(H)
\]
by partitioning a code by its first letter. Applying this estimate
to powers gives $\Th(GH)\le |V(G)|\Th(H)$. Thus including graph
orders imposes additional inequalities on changes of a table as
positions are added. In the construction a single role can have
many digits despite low one-use reward on that channel alone.
A characterization with prescribed orders would have to account
for these constraints.

\paragraph{Unscaled realizations.}
For exact tables the arithmetic of integer code sizes and the
growth rate of their powers cannot be discarded. The common
factor in Theorem~\ref{joint} absorbs the rational prices and
cancels in balanced comparisons. Removing that factor would
require a different argument even for some small windows.
The finite LP describes universal affine inequalities on the
logarithms. It does not settle the realization of arbitrary
unscaled numerical tables or the computation of capacity from
a single graph.

\phantomsection
\end{document}